\documentclass[aps,prl,reprint,amsmath,superscriptaddress,amssymb,nofootinbib,notitlepage]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{tikz}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\NL}{N_{\mathrm{LOCC}}}
\newcommand{\NS}{N_{\mathrm{SEP}}}

\usepackage{needspace}
\usetikzlibrary{arrows.meta}
\definecolor{QPcutIce}{HTML}{DDEFF3}
\definecolor{QPoat}{HTML}{F9E9DB}
\definecolor{QPfocus}{HTML}{12677A}
\definecolor{QPbronze}{HTML}{A14316}
\definecolor{QPedge}{HTML}{475161}
\newtheorem{boxtheorem}{Theorem}[section]
\newtheorem{boxlemma}{Lemma}[section]
\newenvironment{proof}[1][Proof]{\par\noindent\textit{#1.}\ }{\unskip\nobreak\hfill$\square$\par}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ps}{p_{\mathrm{SEP}}}
\newcommand{\pLOCC}{p_{\mathrm{LOCC}}}

\newcommand{\trc}{\operatorname{Tr}}

\newcounter{mainthm}
\newenvironment{mainthm}[1][]{%
 \par\addvspace{6pt}\refstepcounter{mainthm}%
 \noindent\textbf{Theorem~\themainthm\ (#1).}\par\nobreak
 \noindent\itshape\ignorespaces}{\par\addvspace{6pt}}
\definecolor{ink}{HTML}{213955}
\definecolor{tealQ}{HTML}{006F70}
\definecolor{orangeQ}{HTML}{B84218}
\definecolor{bluegray}{HTML}{EDF4F9}
\begin{document}
\hypersetup{pdfauthor={Ziao Tang, Chengkai Zhu, Xin Wang},pdftitle={The Cost of Locality in GHZ-to-W Conversion}}
\title{The Cost of Locality in GHZ-to-W Conversion}
\author{Ziao Tang}
\affiliation{Thrust of Artificial Intelligence, Information Hub,\\
The Hong Kong University of Science and Technology (Guangzhou), Guangzhou 511453, China}

\author{Chengkai Zhu}
\affiliation{QudeLeap Research, Guangzhou 510220, China}

\author{Xin Wang}
\email{felixxinwang@hkust-gz.edu.cn}
\affiliation{Thrust of Artificial Intelligence, Information Hub,\\
The Hong Kong University of Science and Technology (Guangzhou), Guangzhou 511453, China}

\begin{abstract}
The Greenberger--Horne--Zeilinger (GHZ) and W states represent inequivalent forms of multipartite entanglement, yet local operations and classical communication (LOCC) can convert GHZ into W with arbitrarily high fidelity. We determine the cost for any fixed weighted W target, using one GHZ copy per attempt. LOCC matches the leading success probability of separable operations but consumes more GHZ copies per success. Recovering entanglement after unfavorable outcomes minimizes this excess. When no site carries more than half the excitation probability, the excess approaches $1/2$ copy under a recordwise infidelity bound and $3/8$ under a mean bound. At this threshold, the excess remains continuous while the measurement complexity changes abruptly. Approaching the optimum within $\delta$ takes $\Theta(\delta^{-1})$ local steps per attempt below the threshold. At and above it, the budget drops to $\Theta(1)$ for recordwise error and $\Theta(\delta^{-1/2})$ for mean error.
\end{abstract}
\maketitle

\emph{Introduction.---}Multipartite entanglement is a fundamental resource for quantum information processing. A central question is how parties can convert one form of entanglement into another using local operations and classical communication (LOCC). For three qubits, the Greenberger--Horne--Zeilinger (GHZ) and W states represent two inequivalent forms of genuine tripartite entanglement~\cite{dvc}. Exact conversion from GHZ to W is impossible even probabilistically~\cite{cds,chen}. Yet LOCC can approximate W arbitrarily well. Walther \emph{et~al.} demonstrated the protocol with three photons~\cite{walther}.

How much does locality cost in this approximate conversion? A natural benchmark is the class of separable operations (SEP), which allows every complete instrument with product Kraus operators~\cite{bennett}. For bipartite pure inputs, LOCC and SEP generate the same pure-state ensembles~\cite{nielsen,vidal,jp,gg}. For multipartite inputs, they can differ in deterministic convertibility~\cite{hsk,heben} and in the probability of distilling an entangled pair~\cite{ccl}.

Conversion rates and error exponents describe collective processing of many copies~\cite{vrana,sparse,bugar}. We consider conversion from GHZ to a fixed weighted W state one copy at a time [Fig.~\ref{fig:conversion}(a)]. The cost then depends on the tradeoff between accuracy and success probability~\cite{stoch,gunn}. At success probability $p$ the mean cost is $1/p$ copies. Raising $p$ to $p+p^2$ saves $1/(1+p)$ copies, nearly a full copy as $p$ vanishes. The leading success probability alone therefore cannot determine the excess cost of LOCC over SEP.

We find that LOCC consumes a finite number of extra GHZ copies per success despite matching SEP to leading order. Our protocols recover entanglement after unfavorable outcomes. When one site carries half the excitation probability, the required measurement budget changes order while the excess cost remains continuous.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\sffamily\footnotesize,text=ink,
 inner sep=0pt,outer sep=0pt,
 title/.style={anchor=west,font=\sffamily\bfseries\small},
 axes/.style={draw=ink,line width=.5pt},
 rec/.style={draw=orangeQ,line width=1.25pt,dash pattern=on 3.2pt off 1.6pt},
 mean/.style={draw=tealQ,line width=1.25pt},
 empty/.style={draw=ink,line width=.58pt,fill=white},
 full/.style={draw=ink,line width=.58pt,fill=ink}]
\node[title] at (0,44) {(a) Single-copy conversion};
\node[title] at (59,44) {(b) Excess GHZ cost};
\node[title] at (120,44) {(c) Local measurement steps};
\draw[ink!22] (56,1)--(56,46);
\node[anchor=west,align=left] at (38.5,35.5) {LOCC step\\budget $h_\delta$};
\begin{scope}[xshift=-17mm]
\foreach \x in {20.8,30.8,49.9}{
 \begin{scope}[shift={(\x,35.5)}]
 \draw[axes,fill=bluegray,rounded corners=.6mm] (-3.3,-2.7) rectangle (3.3,2.7);
 \draw[axes] (-2.25,-1.15) arc[start angle=180,end angle=0,radius=2.25mm];
 \draw[ink,line width=.7pt,-{Stealth[length=1.2mm,width=1mm]}] (0,-1.25)--(1.5,1.9);
 \end{scope}
}
\foreach \x in {24.1,34.1,43.2}
 \draw[ink,-{Stealth[length=1.25mm]},line width=.47pt] (\x,35.5)--++(3.25,0);
\node at (40.3,35.5) {$\cdots$};
\end{scope}
\draw[ink!52,densely dotted,line width=.55pt] (8.1,32)--(16.6,20.8) (35.6,32)--(26.7,20.8);
\node at (7.2,25.8) {$\mathrm{GHZ}$};
\node at (42,25.8) {$W(\mathbf p)$};
\foreach \j in {0,...,3}{
 \draw[empty] (1.95+3.5*\j,19.5) circle(1.05);
 \draw[full] (1.95+3.5*\j,10.5) circle(1.05);
}
\node at (7.2,15) {$+$};
\draw[ink,-{Stealth[length=2mm]},line width=.8pt] (14.8,15)--(28.5,15);
\node at (21.65,18.3) {$\NL$};
\node at (21.65,11.7) {$\NS$};
\foreach \i in {1,...,4}{
 \pgfmathsetmacro{\y}{26.25-4.5*\i}
 \node[anchor=east] at (37.6,\y) {$\sqrt{p_{\i}}$};
 \ifnum\i>1 \node at (30.25,\y) {$+$};\fi
 \foreach \j in {1,...,4}{
   \ifnum\i=\j \draw[full] (36+4*\j,\y) circle(1.05);
   \else \draw[empty] (36+4*\j,\y) circle(1.05);\fi
 }
}
\draw[empty] (16,2) circle(1.05);
\node[anchor=west] at (19,2) {$\ket{0}$};
\draw[full] (31,2) circle(1.05);
\node[anchor=west] at (34,2) {$\ket{1}$};
\foreach \x in {68,132}{
 \begin{scope}[shift={(\x,0)}]
 \fill[bluegray] (0,10) rectangle (15,34);
 \draw[ink!55,densely dotted] (15,10)--(15,34);
 \draw[axes] (0,34)--(0,10)--(45,10);
 \foreach \t/\lab in {0/{1/4},15/{1/2},30/{3/4},45/1}{
  \draw[axes] (\t,10)--(\t,9);
  \node at (\t,6.8) {$\lab$};
 }
 \node at (22.5,1.6) {Largest excitation probability $p_{\max}$};
 \end{scope}
}
\node at (90,37.8) {$\Lambda=\lim_{\varepsilon\to0}(\NL-\NS)$};
\node at (150,37.8) {Minimum budget $h_\delta$ as $\delta\to0$};
\begin{scope}[shift={(68,10)}]
\foreach \y/\lab in {0/0,15/{3/8},20/{1/2}}{
 \draw[axes] (0,\y)--(-1,\y);
 \node[anchor=east] at (-2,\y) {$\lab$};
}
\draw[rec] (0,20)--(15,20)--(45,0);
\begin{scope}[shift={(-15,0)},x=60mm,y=40mm]
\draw[mean] (.25,.375)--(.5,.375)-- plot coordinates {(0.5050,0.3748013) (0.5100,0.3743091) (0.5150,0.3735820) (0.5200,0.3726511) (0.5250,0.3715379)
 (0.5300,0.3702588) (0.5350,0.3688271) (0.5400,0.3672537) (0.5450,0.3655482) (0.5500,0.3637189)
 (0.5550,0.3617729) (0.5600,0.3597167) (0.5650,0.3575562) (0.5700,0.3552967) (0.5750,0.3529429)
 (0.5800,0.3504994) (0.5850,0.3479702) (0.5900,0.3453590) (0.5950,0.3426693) (0.6000,0.3399045)
 (0.6050,0.3370674) (0.6100,0.3341611) (0.6150,0.3311881) (0.6200,0.3281510) (0.6250,0.3250521)
 (0.6300,0.3218937) (0.6350,0.3186778) (0.6400,0.3154065) (0.6450,0.3120816) (0.6500,0.3087050)
 (0.6550,0.3052782) (0.6600,0.3018031) (0.6650,0.2982810) (0.6700,0.2947135) (0.6750,0.2911020)
 (0.6800,0.2874478) (0.6850,0.2837522) (0.6900,0.2800164) (0.6950,0.2762416) (0.7000,0.2724289)
 (0.7050,0.2685794) (0.7100,0.2646941) (0.7150,0.2607741) (0.7200,0.2568202) (0.7250,0.2528333)
 (0.7300,0.2488145) (0.7350,0.2447644) (0.7400,0.2406840) (0.7450,0.2365740) (0.7500,0.2324351)
 (0.7550,0.2282682) (0.7600,0.2240738) (0.7650,0.2198527) (0.7700,0.2156056) (0.7750,0.2113330)
 (0.7800,0.2070356) (0.7850,0.2027139) (0.7900,0.1983686) (0.7950,0.1940002) (0.8000,0.1896092)
 (0.8050,0.1851961) (0.8100,0.1807615) (0.8150,0.1763058) (0.8200,0.1718296) (0.8250,0.1673331)
 (0.8300,0.1628170) (0.8350,0.1582816) (0.8400,0.1537274) (0.8450,0.1491546) (0.8500,0.1445639)
 (0.8550,0.1399554) (0.8600,0.1353296) (0.8650,0.1306869) (0.8700,0.1260276) (0.8750,0.1213520)
 (0.8800,0.1166604) (0.8850,0.1119533) (0.8900,0.1072308) (0.8950,0.1024933) (0.9000,0.0977411)
 (0.9050,0.0929745) (0.9100,0.0881938) (0.9150,0.0833991) (0.9200,0.0785909) (0.9250,0.0737693)
 (0.9300,0.0689346) (0.9350,0.0640871) (0.9400,0.0592269) (0.9450,0.0543544) (0.9500,0.0494697)
 (0.9550,0.0445730) (0.9600,0.0396647) (0.9650,0.0347448) (0.9700,0.0298136) (0.9750,0.0248713)
 (0.9800,0.0199181) (0.9850,0.0149542) (0.9900,0.0099798) (0.9950,0.0049950) (1.0000,0.0000000)};
\end{scope}
\fill[orangeQ] (15,20) circle(.78);
\fill[tealQ] (15,15) circle(.78);
\draw[ink,fill=white] (45,0) circle(.7);
\node[orangeQ,anchor=west] at (21,20.6) {Recordwise};
\node[tealQ,anchor=west] at (2,11.4) {Mean};
\end{scope}
\begin{scope}[shift={(132,12)}]
\foreach \y/\lab in {0/1,9/{\delta^{-1/2}},18/{\delta^{-1}}}{
 \draw[axes] (0,\y)--(-1,\y);
 \node[anchor=east] at (-1.4,\y) {$\Theta(\lab)$};
}
\draw[ink,line width=1.25pt] (0,18)--(15,18);
\node at (7.5,14.8) {Both};
\draw[ink,fill=white,line width=.8pt] (15,18) circle(.82);
\draw[mean] (15,9)--(45,9);
\draw[rec] (15,0)--(45,0);
\foreach \y/\col in {9/tealQ,0/orangeQ}{
 \fill[\col] (15,\y) circle(.78);
 \draw[\col,fill=white,line width=.6pt] (45,\y) circle(.68);
}
\node[tealQ] at (30,12) {Mean};
\node[orangeQ] at (30,3) {Recordwise};
\end{scope}
\end{tikzpicture}
\caption{Two costs of GHZ-to-W conversion. (a) Each column of circles represents one of four parties. The two GHZ amplitudes are equal. The arrow labels give the optimal mean GHZ consumption per success. Each meter denotes one local step in an LOCC attempt. (b) The excess over SEP is constant up to $p_{\max}=1/2$ for both the recordwise (dashed) and mean (solid) infidelity bounds. (c) At this threshold (filled points), the step budget for achieving excess at most $\Lambda+\delta$ changes order. For $n\ge3$ the curves extend over $1/n\le p_{\max}<1$.}\label{fig:conversion}
\end{figure*}

\emph{Conversion cost.---}For $n\ge3$ sites, we consider the conversion
\begin{equation}
 \frac{\ket{0^n}+\ket{1^n}}{\sqrt2}
 \ \longrightarrow\
 \ket{W(\mathbf p)}=\sum_{i=1}^n\sqrt{p_i}\ket{1_i},
\end{equation}
where only site $i$ is excited in $\ket{1_i}$. Local bases absorb the phases. The excitation probabilities $p_i>0$ sum to one. We write $p_{\max}=\max_i p_i$ and hold $\mathbf p$ fixed as the error tends to zero.

Each attempt starts with one GHZ state and permits any finite sequence of measurements with ideal local storage. Only classical records persist between attempts.

Fix an infidelity tolerance $\varepsilon>0$. For each refined success record $\omega$ with pure output $\ket{\psi_\omega}$, the infidelity is
\[
 \varepsilon_\omega=1-|\langle W(\mathbf p)|\psi_\omega\rangle|^2.
\]
The \emph{recordwise criterion} requires $\varepsilon_\omega\le\varepsilon$ for every successful record. The \emph{mean criterion} requires only that $\EE[\varepsilon_\omega\mid\mathrm{success}]\le\varepsilon$. This is the infidelity of the output after discarding the record.

For $X\in\{\mathrm{LOCC},\mathrm{SEP}\}$, write $p_X$ for the supremal success probability per attempt. The optimal mean consumption per delivery is $N_X=1/p_X$, understood as an infimum~\cite{sm}. The two probabilities share a leading term $p_0$ given by
\begin{equation}\label{scale}
 A_3=\sum_{i<j<k}p_i p_j p_k,\qquad p_0=\sqrt{\varepsilon/A_3}.
\end{equation}

\begin{mainthm}[Resource cost of locality]\label{th:cost}
Under either accuracy criterion, as $\varepsilon\downarrow0$,
\begin{align}
 \NS&=1/p_0+O(p_0),\label{sep}\\
 \NL-\NS&=\Lambda+o(1).\label{cost}
\end{align}
For $p_{\max}\le1/2$, the limiting excess cost is
\[
 \Lambda=\begin{cases}
 1/2 & \text{recordwise},\\
 3/8 & \text{mean}.
 \end{cases}
\]
For $p_{\max}>1/2$, $\Lambda$ is a strictly decreasing function of $p_{\max}$ alone [Eq.~\eqref{loss}].
\end{mainthm}

Let $E_G$ denote one minus the maximum squared overlap with a product state~\cite{wei,tam}. The recordwise excess equals the smaller geometric entanglement of the input and target,
\begin{align}
 \Lambda
 &=\min\{E_G(\mathrm{GHZ}_n),E_G(W(\mathbf p))\}\nonumber\\
 &=\min\{1/2,1-p_{\max}\}.\label{geom}
\end{align}
For $p_{\max}<1/2$ the input sets the cost. Otherwise a single excitation at a most populated site is a closest product state of the target~\cite{sm}.

For either error criterion, Theorem~\ref{th:cost} gives
\begin{equation}\label{eq:secondorder}
 \pLOCC=\ps-\Lambda\,\ps^2+o(\ps^2).
\end{equation}
The quadratic gap in success probability thus determines the excess cost in Fig.~\ref{fig:conversion}(b).

The two criteria are endpoints of a continuous family. For a fixed $1\le q<\infty$, impose $(\EE[\varepsilon_\omega^q\mid\mathrm{success}])^{1/q}\le\varepsilon$. For $p_{\max}\le1/2$ the limiting excess under this criterion is
\begin{equation}\label{moment}
 \Lambda=\frac12-\frac{1}{4(q+1)} .
\end{equation}
At $q=1$ this gives $3/8$. Taking $q\to\infty$ after the small-error limit recovers the recordwise cost.

\emph{Achievability by recovering entanglement.---}To attain the costs in Theorem~\ref{th:cost}, we recover entanglement after an unfavorable outcome. For $p_{\max}\le1/2$, this saves half a GHZ copy per delivery. Under the mean criterion, the higher accuracy of the recovered states saves another eighth.

Each product Kraus operator maps GHZ to a sum of at most two product vectors. An exact weighted W state requires more for $n\ge3$~\cite{cds,chen}. Subtracting two nearly parallel product vectors can nevertheless cancel the vacuum and isolate the desired single excitation to leading order.

Each party measures at setting $s>0$ and reports a sign. A negative or positive sign product selects odd or even parity, respectively~\cite{sm}. For small $s$ the outputs are proportional to
\begin{align*}
 \ket O&=\sqrt s\ket{W(\mathbf p)}+O(s^{3/2}),\\
 \ket E&=\ket{0^n}+s\sum_{i<j}\sqrt{p_i p_j}\ket{1_i1_j}+O(s^2),
\end{align*}
where $\ket{1_i1_j}$ has excitations only at sites $i$ and $j$. The probability of odd parity is $s-s^2+O(s^3)$, so $s$ sets the leading success probability. The first correction to $\ket O$ has three excitations, giving infidelity $A_3s^2+O(s^4)$. At the prescribed tolerance, $s=p_0+O(p_0^3)$. Accepting only odd parity therefore costs $1/p_0+1+O(p_0)$ copies per delivery, one more than SEP in the limit.

\emph{Recovering the even outcome.---}In $\ket E$ the vacuum remains coherent with the excited pairs. A filter at site $i$ can turn the vacuum into $\ket{1_i}$ and each pair $\ket{1_i1_j}$ into $\ket{1_j}$. With the amplitudes matched, these alternatives reproduce the entire odd state. The filter succeeds with probability $p_i s^2+O(s^4)$, saving $p_i$ copies per delivery in the limit. At $p_i=1/2$ this alone achieves the recordwise optimum.

If the filter fails, site $i$ loses its entanglement. A weaker measurement leaves open the possibility of another try on the same copy. The parties cycle through the sites, lowering their settings from $s$ to zero in small equal steps. When a fraction $v$ of the initial setting remains, a successful retry delivers the odd state at $sv$. In the limit of fine steps, the retries in an interval of width $dv$ contribute probability $s^2v\,dv$ to leading order~\cite{sm}. By Eq.~\eqref{eq:secondorder}, this saves $\int_0^1v\,dv=1/2$ copies per delivery.

\emph{Redistributing the error.---}To leading order, retries between $v$ and $v+dv$ account for a fraction $sv\,dv$ of deliveries, each with only $v^2$ times the initial infidelity. They lower the mean infidelity by a relative amount $sv(1-v^2)\,dv$. Under the mean criterion we can increase the initial success probability by raising $s$. Since the initial infidelity scales as $s^2$, this interval permits a relative increase in $s$ of $sv(1-v^2)\,dv/2$. Write $H(v)\,dv$ for the saving from this interval, including any gain from raising $s$. For $p_{\max}\le1/2$ we obtain $1-\Lambda=\int_0^1 H(v)\,dv$ with~\cite{sm}
\begin{equation}\label{eq:cycling}
 H(v)=\begin{cases}
 v &\text{recordwise},\\
 v+v(1-v^2)/2 &\text{mean}.
 \end{cases}
\end{equation}
The second term integrates to $1/8$, leaving an excess of $1-1/2-1/8=3/8$ copies. For the $q$th moment it becomes $v(1-v^{2q})/(2q)$, giving Eq.~\eqref{moment}. Above half, favoring the most populated site improves on equal cycling, as we show below.

\emph{Converse under local measurements.---}Could a different first measurement save more? To test an arbitrary protocol, change the relative sign in the GHZ input from $+$ to $-$~\cite{cui}. For the parity measurement this exchanges $\ket O$ and $\ket E$. Let $r$ and $r_-$ be the probabilities of the same refined record $\omega$ on the original and sign-reversed inputs. The local maps along $\omega$ send $\ket{0^n}$ and $\ket{1^n}$ to two product vectors. As the output approaches the target, both normalized vectors approach the vacuum up to phases. Shifting their common center produces two-excitation errors orthogonal to the leading three-excitation error. Optimizing this displacement gives~\cite{sm}
\begin{equation}\label{eq:ratio}
 r/r_-\le\sqrt{\varepsilon_\omega/A_3}\,[1+O(\varepsilon_\omega)] .
\end{equation}
For recordwise error, summing over successes and using $\sum r_-\le1$ gives the SEP upper bound. Under the mean criterion, multiplying each $r$ by $(3-\varepsilon_\omega/\varepsilon)/2$ can only increase the sum. The weighted bound is largest at $\varepsilon_\omega=\varepsilon$ to leading order, since $\sqrt{y}(3-y)/2\le1$ for $y=\varepsilon_\omega/\varepsilon\ge0$. A separable completion of the parity filter attains $\ps=p_0+O(p_0^3)$~\cite{sm}.

LOCC imposes a further restriction. Each measurement changes the local map at just one site $i$. Let $z_i$ be the overlap of the two normalized columns of the cumulative map at $i$, and $w_i$ the product of their norms. Denote the updated values after outcome $k$ by $z_{ik}$ and $w_{ik}$. Completeness and Cauchy--Schwarz give
\[
 \sum_k w_{ik}z_{ik}=w_i z_i,\qquad \sum_k w_{ik}\le w_i .
\]
Assign the missing weight to zero overlap. By Jensen's inequality any nonnegative, separately concave function of the overlaps, weighted by $\prod_i w_i$, can only decrease in sum~\cite{abel,sm}.

For small $\varepsilon_\omega$, $1-|z_i|=2p_i(r/r_-)[1+O(\sqrt{\varepsilon_\omega})]$ at every site~\cite{sm}. Equation~\eqref{eq:ratio} thus sets the scale $2p_i p_0$ for the separation at tolerance $\varepsilon$. Define the capped relative separations and their minimum by
\[
 x_i=\min\{1,(1-|z_i|)/(2p_i p_0)\},\qquad u=\min_i x_i .
\]
The smallest separation $u$ limits recovery. We seek a separately concave function $V$ on $[0,1]^n$ satisfying $V(\mathbf0)=0$ and $\partial_iV\ge p_i H(u)$. For the functions below, the overlap estimate~\cite{sm} bounds the saving by $V$ at the initial point $\one=(1,\ldots,1)$,
\begin{equation}\label{prob}
 \pLOCC\le p_0-[1-V(\one)]p_0^2+o(p_0^2).
\end{equation}
With $\bar x=\sum_i p_i x_i$ the weighted mean separation, take
\begin{equation}\label{easy}
 V=H(u)(\bar x-u)+\int_0^u H(t)\,dt .
\end{equation}
For $x_i>u$ the slope is $p_iH(u)$. When $i$ alone sets the minimum the slope gains $(\bar x-u)H'(u)$ and
\begin{equation}\label{curvature}
 \partial_i^2 V=(2p_i-1)H'(u)+(\bar x-u)H''(u).
\end{equation}
For $p_{\max}\le1/2$ both terms are nonpositive and the slopes jump only downwards. Hence $V(\mathbf1)=\int_0^1H$ matches the cycling protocol.

For $p_{\max}>1/2$, the curvature in Eq.~\eqref{curvature} can be positive. The dominant site can then improve the saving by lowering its setting ahead of the others. Let $v_D$ and $v_L$ be the fractions of the initial setting remaining at the dominant site and at the lighter sites, respectively. The latter move in turn. Write $a=\max\{1/2,p_{\max}\}$ and $b=1-a$. For $v_D\le v_L$, lowering $v_D$ earns $aH(v_L)$ per unit decrease, while lowering $v_L$ earns $bH(v_D)$. The optimal order selects the larger of $aH'(v_L)$ and $bH'(v_D)$ on each infinitesimal rectangle. Pairing the dominant site with each other site in the converse gives the same gain~\cite{sm}. Since $H(1)-H(0)=1$ and $a+b=1$, the two gains sum to one after integration. Integrating their minimum gives the excess for all targets,
\begin{equation}\label{loss}
 \Lambda=\int_0^1\!\!\int_0^1\min\{aH'(v_L),bH'(v_D)\}\,dv_L\,dv_D .
\end{equation}
For $p_{\max}\le1/2$, setting $a=b=1/2$ recovers the cycling result.

\emph{Measurement complexity.---}Once $p_{\max}$ reaches $1/2$, a single filter at the most populated site achieves the recordwise optimum. Below half our protocol uses progressively finer steps. Could a different sequence of local measurements attain the same cost at bounded depth?

For an LOCC protocol $\mathcal T$ with success probability $p_{\mathcal T}$, let $D$ count the local measurements in one attempt, successful or not. Each single-site instrument counts as one step [Fig.~\ref{fig:conversion}(a)]. We bound its maximum, its mean, or its quantile at a fixed level in $(0,1)$. For each choice, $h_\delta$ is the smallest positive integer budget allowing a family of protocols with
\[
 \limsup_{\varepsilon\downarrow0}
 \big(p_{\mathcal T}^{-1}-\NS\big)\le\Lambda+\delta .
\]
The slack $\delta$ measures extra GHZ copies per success. Counting communication rounds gives a different complexity measure~\cite{liu}.

\begin{mainthm}[Measurement complexity]\label{th:depth}
For each fixed target, all three budgets have the same asymptotic orders as $\delta\downarrow0$.
\begin{equation}\label{eq:depthmain}
 h_\delta=
 \begin{cases}
 \Theta(\delta^{-1}) & p_{\max}<1/2,\\
 \Theta(\delta^{-1/2}) & p_{\max}\ge1/2,\ \text{mean},\\
 \Theta(1) & p_{\max}\ge1/2,\ \text{recordwise}.
 \end{cases}
\end{equation}
The orders for the mean criterion also hold for every fixed finite moment $q\ge1$ with its own optimal excess.
\end{mainthm}

For the four-party example in Fig.~\ref{fig:conversion}(b,c), increasing $p_{\max}$ from $1/4$ to $1/2$ leaves both excess costs unchanged. At $1/2$, four local measurements suffice for the recordwise optimum. Under the mean criterion the required budget still diverges, but its exponent drops from one to one half.

Equation~\eqref{curvature} explains the change. At $p_{\max}=1/2$ the recordwise curvature vanishes for the most populated site. This site can wait for the other $n-1$ signs and filter directly for odd parity, using $n$ steps in total. For every fixed finite $q$, the strictly decreasing marginal gain still favors many small steps.

For the upper bounds, a grid with $K$ intervals costs $O_n(K)$ steps. Below half the error of the grid approximation to $\int_0^1 H(v)\,dv$ is $O(1/K)$. At and above half, for finite $q$, the ordered schedule loses only on grid squares crossed by $aH'(v_L)=bH'(v_D)$. There are $O(K)$ such squares, each of area $K^{-2}$ with a gain difference $O(1/K)$. The loss is therefore $O(K^{-2})$.

The converse must also rule out fast failures followed by rare, long successes. Retaining the loss in the concavity estimate charges a quadratic penalty for each advance of the minimum below half. At and above half, for finite $q$, the interval on which the order of two steps matters shrinks with the advance, giving a cubic penalty. Over $D$ steps this gives a penalty of order at least $(1+D)^{-\nu}$, with $\nu=1$ below the threshold and $\nu=2$ at or above it for finite $q$.

To average this bound over physical attempts, assign each node the weight $(\prod_i w_i)(1+\Re\prod_i z_i)$. It is conserved after completing the overlap splits at zero and bounded by the physical reach probability on every real node. The added branches stop immediately. Only $O(p_0)$ weight reaches success. Averaging over all attempts on the GHZ input gives, for some $c>0$~\cite{sm},
\[
 \frac{p_0-p_{\mathcal T}}{p_0^2}-\Lambda
 \ge c\,\EE_{\rm GHZ}[(1+D)^{-\nu}]-o(1).
\]
In either regime with diverging depth, a fixed fraction of short attempts would leave a positive gap. Even a typical failure requires a growing number of measurements.

The extra steps yield rare successes well inside the error tolerance. For $p_{\max}\le1/2$ and finite $q$, every protocol family attaining the optimal second-order coefficient must reproduce the cycling protocol's distribution on any fixed interval $0<l<h<1$~\cite{sm},
\begin{equation}\label{rare}
 \Pr\{\mathrm{success},\,l<\varepsilon_\omega/\varepsilon<h\}
 =\tfrac12(h-l)p_0^2+o(p_0^2).
\end{equation}
This probability is per attempt. Perturbing the error penalty in either direction inside the interval fixes its weight. These records form a vanishing fraction of deliveries yet contribute at precisely the order that determines the excess cost.

\emph{Discussion.---}The gap between LOCC and SEP vanishes in success probability but remains finite in copies per conversion. At $p_{\max}=1/2$ the recordwise excess still equals the geometric entanglement of the GHZ input, yet a single conditional filter recovers as much as an arbitrarily fine sequence of retries.

The limit $q\to\infty$ separates the two costs in another way. For $p_{\max}\ge1/2$ the excess approaches its recordwise value continuously, yet every fixed finite moment requires a diverging step budget. The recordwise optimum takes at most $n$ steps.

The depth laws hold at fixed populations. This leaves a crossover unresolved. If $p_{\max}$ approaches $1/2$ from below as the allowed excess $\delta$ shrinks, at what distance from half does the critical depth law take over?

A second question concerns storage. Even a single wait can suppress recovery by destroying coherence between the vacuum and the pair sector~\cite{sm}. If coherence decays after each measurement, the optimal point to abandon an input must balance this loss against the value of another retry.

\emph{Data and code availability.---}Equations~\eqref{loss} and \eqref{eq:depthmain} determine Fig.~\ref{fig:conversion}(b,c). The Supplemental Material gives the formulas for Fig.~\ref{fig:grid}. A partial Lean formalization of the two main theorems, based on Lean-QIT~\cite{leanqit}, is available at \href{https://github.com/QuAIR/GHZ-to-W-Conversion}{\nolinkurl{github.com/QuAIR/GHZ-to-W-Conversion}}.

\begin{acknowledgments}
\emph{Acknowledgments.---}The authors used OpenAI Codex for mathematical derivations, numerical checks, literature searches, figures and writing.
\end{acknowledgments}
\onecolumngrid
\clearpage
\twocolumngrid

\onecolumngrid
\clearpage
\setcounter{secnumdepth}{3}
\phantomsection\label{sm:start}
\begin{center}
{\large\bfseries Supplemental Material for\\[4pt]The Cost of Locality in GHZ-to-W Conversion}\\[4pt]
Ziao Tang, Chengkai Zhu, and Xin Wang
\end{center}
\setcounter{figure}{0}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\theHfigure}{supp.\arabic{figure}}
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{supp.\arabic{equation}}
\appendix
\counterwithout*{equation}{section}

\noindent\textbf{Guide to the proofs.}
Appendices~\ref{sec:Wmain}--\ref{app:weightedw} prove Theorem~\ref{th:cost}. We pass from repeated attempts to one instrument, optimize the SEP probability, then bound the expected gain from a sequence of local measurements and construct protocols that attain the bound. Appendix~\ref{app:penalty} extends the proof to convex penalties, including all finite moments.

Appendix~\ref{app:path} proves Theorem~\ref{th:depth} by keeping the loss at each step of the same argument. Appendix~\ref{app:rigidity} determines the distribution of errors inside the tolerance interval. Appendix~\ref{app:grid} gives the exact performance of synchronized checks. Appendices~\ref{app:rescue} and~\ref{app:noise} study recovery after the first check when sites can act jointly or the stored state dephases.
\section{Conversion and delivery}\label{sec:Wmain}
Write $\ket{\Gamma_r}=r^{-1/2}\sum_{j=1}^r\ket{j}^{\otimes n}$, with $\ket{\Gamma_2}=\ket{\mathrm{GHZ}_n}$ after relabeling. We omit ket delimiters where convenient.
Our target is $T=\sum_i h_i\ket{1_i}$ (the state $\ket{W(\mathbf p)}$ up to local phases), where $\ket{1_i}$ has a single excitation at $i$,
$p_i=|h_i|^2>0$, $\sum_i p_i=1$ and $n\ge3$.
We use $p_{\max}=\max_i p_i$, $A_3=\sum_{i<j<k}p_i p_j p_k$ and $p_0=\sqrt{\varepsilon/A_3}$ throughout.
For a refined success record $\omega$ with normalized pure output $Y$, write $\varepsilon_\omega=1-|\langle T|Y\rangle|^2$.
We bound either its conditional mean or each refined success value by $\varepsilon$.
Refining the instrument preserves the mean. SEP means a complete separable instrument.
LOCC permits any finite number of rounds. Our limits hold at fixed target.
\paragraph{From one attempt to one delivery.}
Use one fresh $\Gamma_r$ per attempt until success almost surely. Only classical records survive between attempts. Let $\NL$ and $\NS$ be the infima of the expected copy count for LOCC and SEP under the chosen error bound on delivery. For positive one-copy optima,
\begin{equation}\label{eq:delivery}
 \NL=\frac{1}{\pLOCC},\qquad \NS=\frac{1}{\ps},\qquad
 \NL-\NS=\frac{\ps-\pLOCC}{\pLOCC\,\ps}.
\end{equation}

For the mean criterion take the score $f(\varepsilon_\omega)=\varepsilon_\omega$ and for a convex penalty in Appendix~\ref{app:penalty} take $f(\varepsilon_\omega)=\phi(\varepsilon_\omega/\varepsilon)$. For recordwise error restrict each successful branch separately. In all cases repeating a fixed instrument of probability $p$ costs $1/p$ copies on average. Conversely, weight each attempt history by its reach probability divided by the finite expected count $N$, integrating over continuous records. The weights sum to one by the tail formula. Under these weights the mean of the pair consisting of the success probability and the unnormalized score is $(1/N,\EE[f(\varepsilon_\omega)\mid\mathrm{delivery}]/N)$. For a recordwise bound one can take $f=0$.

Three histories suffice to match this pair by Carath\'eodory. Indeed a barycenter belongs to the convex hull even if it is not closed. In the relative interior of the closure, enclose it in a simplex with vertices in the hull. On the boundary a supporting hyperplane contains the law almost surely, reducing the dimension. A finite mixture preserves both operation classes and recordwise bounds. For depth constraints the initial classical choice is free. Including the physical mean number of steps or the probability of finishing within $h$ steps as a third coordinate requires at most four histories. The resulting distribution of attempts is weighted by reach, not conditioned on success. A pathwise bound is preserved without another coordinate.
\section{The separable benchmark}\label{app:sep}
\subsection{Testing the unused phases}
Destructive interference on one input can become constructive on another. Suppose a product outcome sends the two terms of $\Gamma_2$ to $\sqrt p\,X_1$ and $\sqrt p\,X_2$, with $\|X_1+X_2\|=1$. Reversing the relative phase \cite{cui} changes its probability from $p$ to $p(2M-1)$, where $M=\|X_1\|^2+\|X_2\|^2$. Thus a large $M$ forces $p$ to be small even if the reversed phase is never supplied.

\Needspace{10\baselineskip}
\begin{boxtheorem}[Pure-state ensembles attainable by SEP]\label{thm:ensemble}
For $n,r\ge2$, a single SEP instrument on $\Gamma_r$ can herald a finite ensemble of pure states $\psi_b$ with unconditional probabilities $p_b>0$ if and only if there exist product vectors $X_{bj}$, possibly zero, such that
\begin{align}
 &\psi_b=\sum_{j=1}^r X_{bj},\qquad M_b=\sum_{j=1}^r\|X_{bj}\|^2,\\
 &\sum_b p_b\le1,\qquad \sum_b p_b(rM_b-1)\le r-1 .\label{eq:budget}
\end{align}
The same criterion holds if only the trace-nonincreasing success map is required to be separable.
\end{boxtheorem}

The second inequality accounts for the other $r-1$ Fourier phases. The larger the cancellation cost $M_b$, the less probability one can assign to that expansion.

\paragraph{Necessity.}
Let $\mathcal D$ span the constant strings, $G=\ket{\Gamma_r}\bra{\Gamma_r}$ and $\Pi=I_{\mathcal D}-G$. For each product record $K$ of probability $q>0$, $X_j=K\ket{j^n}/\sqrt{rq}$ gives $\trc(\Pi K^\dagger K)=rqM-q$. Summing costs at most $\trc\Pi=r-1$. For each pure flag keep the least costly refined expansion. Zero-probability records only add nonnegative trace.

\Needspace{10\baselineskip}

\begin{boxlemma}[Balancing a product expansion]\label{lem:balance}
For a unit vector $\psi=\sum_{j=1}^r X_j$ of cost $M$, some finite family of product maps $K$ satisfies $K\Gamma_r=\psi$ with average effect $E$ obeying
\[
 E|_{\mathcal D}=G+\frac{rM-1}{r-1}\Pi,\qquad
 E_{ss}\le M\quad(s\text{ nonconstant}).
\]
Every nonconstant string is an eigenvector of $E$.
\end{boxlemma}

\begin{proof}
Choose $L=\bigotimes_i L_i$ with $L\ket{j^n}=\sqrt r X_j$ by giving every local column $j$ the same squared norm $a_j=(r\|X_j\|^2)^{1/n}$. A phase can go at one site. These intermediate maps need not be contractions.
Use the maps $LU_\pi D$ where $U_\pi$ permutes labels identically at every site and $D$ assigns independent uniform cube roots of unity to every label at the first $n-1$ sites. At the last site use the inverse product for each label. Both operations preserve the input.

In the phase average the entry indexed by strings $s,t$ survives only if
$e_{s_i}-e_{t_i}=e_{s_n}-e_{t_n}$ for every $i<n$, with $e_j$ a coordinate vector. Congruence modulo three suffices since the differences of these entries have modulus at most two. Thus either $s=t$ or both strings are constant. The permutation average on $\mathcal D$ has constant diagonal and constant off-diagonal entries, trace $rM$ and expectation one on $\Gamma_r$. This fixes the block. On any other string the product of squared column norms is bounded by the arithmetic mean of their $n$th powers. Averaging over the common permutation gives
\[
 E_{ss}=\EE_\pi\prod_i a_{\pi(s_i)}
 \le\frac1n\sum_i\EE_\pi a_{\pi(s_i)}^n=M .
\]
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ensemble}]
Scale each product map by the square root of its averaging weight times $\sqrt{p_b}$. The residual $R=I-\sum_b p_b E_b$ is positive on $\mathcal D$ by \eqref{eq:budget}. Its diagonal there equals $d_0=1-\sum_b p_bM_b$. Every outside diagonal entry is at least $d_0$.
The block has Fourier eigenvectors $r^{-1/2}\sum_j\omega^{kj}\ket{j^n}$ with eigenvalues $\mu_k\ge0$, where $\omega=\exp(2\pi i/r)$ and $0\le k<r$. Average the outer product of
\[
 v_k=\Big(\sum_j\omega^{kj}\ket j\Big)\otimes
             \Big(\sum_j\ket j\Big)^{\otimes(n-1)}
\]
over the same phase group. It gives $r$ times the corresponding Fourier projector inside and the identity outside. Summing with weights $\mu_k/r$ leaves a nonnegative diagonal remainder since $\sum_k\mu_k/r=d_0$. Each rank-one product effect can be realized by a product row followed by preparation of a fixed product state. This completes the instrument, even if the failure probability on $\Gamma_r$ is zero.
\end{proof}

\subsection{Coordinates near a W state}
Write $\Phi(z)=\bigotimes_i(\ket0+z_i\ket1)$.
First take equal populations and positive amplitudes.
Averaging a two-term expansion over permutations can increase its length. To avoid assuming symmetry (see also \cite{karpat}), normalize the mean single-excitation amplitude of the output $Y$ to one. Since $Y-E_1\perp E_1$ for $E_1=\sqrt n W_n$, the constraint is
\begin{equation}\label{eq:ball}
 \|Y-E_1\|^2\le R^2=n\varepsilon/(1-\varepsilon).
\end{equation}
At each site $i$ take slices $U_0,U_1$ on two other sites, fixing every remaining bit to zero. They tend to $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$. Invertibility of $U_0$ forces both local vacuum factors at $i$ to be nonzero and the two factor matrices on the other sites to be invertible. Cancelling the common right factor shows that $U_1U_0^{-1}$ is similar to the diagonal matrix of excited-to-vacuum ratios at $i$. Its nonzero nilpotent limit rules out exact rank two and forces both ratios to zero.

Write $Y=c_+\Phi(z^+)+c_-\Phi(z^-)$ with $c_\pm$ the vacuum amplitudes. Let $a=c_++c_-$, $m=(z^++z^-)/2$, and $b=\one+\beta$ the vector of single-excitation amplitudes, with $\sum_i\beta_i=0$. The identity
$b=a m+(c_+-c_-)(z^+-z^-)/2$ forces $|c_+-c_-|\to\infty$. Put $t=1/(c_+-c_-)$, $s=t^2$ and $u=b-a m$. These choices give
\begin{equation}\label{eq:chart}
 c_\pm=(a\pm t^{-1})/2,\quad z^\pm=m\pm tu,\quad
 Y=a\,P+Q,\quad L=P+asQ ,
\end{equation}
where $P=[\Phi(m+tu)+\Phi(m-tu)]/2$ and $Q=[\Phi(m+tu)-\Phi(m-tu)]/(2t)$. Only even powers of $t$ survive in $P$ and $Q$, so both are polynomials in $(a,m,\beta,s)$ regular at $s=0$. The difference of the two product terms is $L/t$. A phase $e^{i\phi}$ on the excited level at every site followed by a global phase $e^{-i\phi}$ preserves \eqref{eq:ball}. It sends $(a,m,\beta,s)$ to $(e^{-i\phi}a,e^{i\phi}m,\beta,e^{2i\phi}s)$. We may take $s>0$.

\subsection{Passing from individual records to the mean}
For all populations, the geometry proved in Sec.~\ref{app:affine} gives
$p/p_-\le\sqrt{\varepsilon_\omega/A_3}(1+O(\varepsilon_\omega))$ at small actual infidelity $\varepsilon_\omega$,
where $p_-$ is the probability of the same record on the reversed phase.
Thus $p g(\varepsilon_\omega)\le p_0(1+O(p_0^2))p_-$ for $g(\varepsilon_\omega)=(3-\varepsilon_\omega/\varepsilon)/2$.
Indeed, only $\varepsilon_\omega\le3\varepsilon$ matters and $\sqrt x(3-x)/2\le1$ for $x\ge0$.
Sum over successes using $\sum p_-\le1$ and $\sum pg(\varepsilon_\omega)\ge\sum p$.
To attain this precision use the normalized difference of $\Phi(\sqrt s h)$ and $\Phi(-\sqrt s h)$.
The odd and even squared norms after division of the difference and sum by two
are $s+A_3s^3+O(s^5)$ and $1+O(s^2)$, respectively.
Their ratio is the achievable probability by Theorem~\ref{thm:ensemble}, since phase reversal
interchanges the two vectors. At error $\varepsilon$ one has $s=p_0+O(p_0^3)$.
Hence $\ps=p_0+O(p_0^3)$ under either constraint.
\section{One converse for equal and unequal W states}\label{sec:maxoverlap}

We use the target and notation of Appendix~\ref{sec:Wmain}. We reduce the converse to a function of $n$ real variables. Appendix~\ref{app:weightedw} constructs it by pairing sites.

On a refined record, write the Gram matrix of the cumulative map at site $i$ as
\[
 E_i=\begin{pmatrix}a_i&d_i\\\bar d_i&b_i\end{pmatrix},\quad
 w_i=\sqrt{a_i b_i},\quad z_i=d_i/w_i,\quad W=\prod_i w_i .
\]
Set $z_i=0$ if $w_i=0$. The overlap $z_i$ lies in the complex unit disk. With $Z=\prod_i z_i$ and $D_{\rm col}=(\prod_i a_i+\prod_i b_i)/2$, the probabilities on the original and phase-reversed inputs are $p=D_{\rm col}+W\Re Z$ and $p_-=D_{\rm col}-W\Re Z$.

Completeness of an update at site $i$ gives $\sum_k w_{ik}z_{ik}=w_i z_i$ and
$\sum_k w_{ik}\le w_i$ by Cauchy--Schwarz. Assign the missing weight to zero.
By Jensen's inequality $W$ times any nonnegative separately concave function
of the overlaps cannot increase in sum. If $w_i=0$ all descendants have zero weight.
Take $g(\varepsilon_\omega)=(3-\varepsilon_\omega/\varepsilon)/2$ for the mean and $g(\varepsilon_\omega)=1$ on permitted individual records.
Use $H(t)=(3t-t^3)/2$, $\tau=1$ for mean error and $H(t)=t$, $\tau=1-\eta$ for recordwise errors. For $0<\eta<1/4$ put $P(t)=(1-\eta)H(t)+\eta(2t-t^2)$ and $B(x)=P(\min_i x_i)$.

\begin{boxlemma}[A sufficient condition for a W-state converse]\label{lem:max}
For each $\eta$ let $V$ on $[0,1]^n$ be separately concave and Lipschitz, with piecewise Lipschitz first derivatives along each coordinate and finitely many slope jumps. Use one-sided derivatives at corners. Suppose
\begin{equation}\label{eq:max}
 V(0)=0,\qquad V_i:=\partial_i V\ge p_i B,\qquad
 L_\eta=1-V(\one)\longrightarrow L\quad(\eta\downarrow0).
\end{equation}
Then $\pLOCC\le p_0-L p_0^2+o(p_0^2)$ as $\varepsilon\downarrow0$. For mean error the bound holds in the LOCC closure.
\end{boxlemma}

\begin{proof}
For $\lambda=2\tau p_0$ set $x_i=\min\{1,(1-|z_i|)/(\lambda p_i)\}$, $d=\sum_i p_i x_i$, $f(t)=2t-t^2/2$. Use the test
\[
 F=W\big[BR+\lambda V(x)+\eta\lambda\sum_i f(x_i)\big],\quad
 R=1-G(Z)-\lambda d+\eta\lambda,\quad G(Z)=\Re Z+\tfrac12(\Im Z)^2.
\]
The term $(\Im Z)^2/2$ vanishes on real retries. Since $G(Z)\le |Z|\le\prod_i(1-\lambda p_i x_i)$, we have $R\ge\eta\lambda/2$ for small $\lambda$. Combining this with $1-G(Z)\ge(1-\Re Z)^2/2$ gives $R\ge c_\eta[\lambda+(1-\Re Z)^2]$ for some $c_\eta>0$. Hence $F\ge0$.

Appendix~\ref{app:disk} proves that $F/W$ is separately concave in the complex overlaps and gives the second estimate below. At the root $x=\one$, $Z=0$. For a success of probability $p$ and error $\varepsilon_\omega$, use $g(\varepsilon_\omega)=(3-\varepsilon_\omega/\varepsilon)/2$ for mean error and $g(\varepsilon_\omega)=1$ on individually allowed records. Then
\begin{equation}\label{eq:affinew}
 F_{\rm root}=1-2\tau p_0 L_\eta+O_n(\eta p_0),\qquad
 p_0 F\ge p\big[(1-\tau p_0 L_\eta)g(\varepsilon_\omega)-o_\eta(p_0)\big].
\end{equation}
Summing uses $\sum p g(\varepsilon_\omega)\ge\sum p$ and $\sum F\le F_{\rm root}$. It gives $\pLOCC\le p_0[1-\tau p_0 L_\eta+O_n(\eta p_0)+o_\eta(p_0)]$. Send $p_0$ and then $\eta$ to zero.
\end{proof}

\Needspace{9\baselineskip}\section{Proof of the local and terminal estimates}\label{app:disk}

\subsection{Exact optimization for overlap rewards}
\begin{boxtheorem}[A disk envelope]\label{thm:envelope}
Fix two columns per site. Starting at their current maps, maximize the sum over terminal records of $W f(z)$ for continuous nonnegative $f$ on the closed polydisk. Over finite trees of local instruments the supremum is $W$ times the least separately concave majorant of $f$ evaluated at the current overlaps. A term with $W=0$ is zero. Moreover, starting at $W>0$, any finite tree can be replaced, without increasing its depth, by one preserving the ratio of the two column norms at each active site and giving at least as much reward simultaneously for every such $f$.
\end{boxtheorem}
\begin{proof}
For positive $W$, a finite convex split $z_i=\sum_k t_k z_{ik}$ can always be implemented with $w_{ik}=t_k w_i$. Choose child Gram matrices with diagonals $t_k(a_i,b_i)$ and off-diagonal $t_k w_i z_{ik}$. They are positive and sum to the parent Gram. Indeed the stacked child columns have the same Gram as the parent pair, so an isometry on their span sends the parent columns to the stack. Extend the measurement on the orthogonal complement and read the stack index locally. This works also at a rank-deficient parent.

To replay a given tree, at a node of positive weight use the original ratios $t_k=w_{ik}/w_i$ and original child overlaps. Drop zero-weight children and add a terminal child at overlap zero with the missing weight, if positive. This is a convex split by completeness. Apply the preceding implementation using the \emph{current} diagonals of the replayed tree. Each retained child has the original overlaps and weight, although its individual column norms may differ. Iterate at its original next site. The auxiliary leaves contribute nonnegative rewards and require no further action. Thus no extra depth is needed. This argument would fail for a signed reward if the auxiliary leaves had negative value.

If $W=0$ all descendants have zero weight. For one local instrument per step, set
\begin{equation}
 C_0=f,\qquad C_{h+1}=\max_i\mathcal C_i C_h ,
\end{equation}
where $\mathcal C_i$ takes the concave envelope from above in coordinate $i$ alone. Equivalently it maximizes the average over splits of $z_i$. By replay and implementation, $WC_h$ is the optimal reward at depth at most $h$. The first site chooses the split and subsequent sites optimize independently on each child. A trivial split allows stopping.

Three children suffice. Each split preserves total mass and two real components of the barycenter. With more children the vectors $(1,\Re z_{ik},\Im z_{ik})$ are dependent. Move the weights along a dependence without decreasing the average continuation value until one vanishes, then repeat. A maximum exists by induction from continuous $f$. The triples of weights and points lie in a compact space with a closed barycenter constraint. Along any convergent sequence of parents, taking a subsequence of maximizing triples realizing the limsup and then a convergent subsequence proves upper semicontinuity at the next step. This also ensures attainment in the next maximization.

Writing $\mathcal C$ for the least separately concave majorant, we have $\sup_{\mathcal T}\sum_{\ell\in\mathcal T_{\rm leaves}} W_\ell f(z_\ell)=W\,(\mathcal C f)(z)$. The increasing limit of $C_h$ dominates $f$ and is separately concave by passing each finite split inequality to the limit. Jensen bounds every $C_h$ by every separately concave majorant. This proves the formula.
\end{proof}
The three-outcome optimizer may depend on $f$, whereas replay works simultaneously for all such rewards. These are statements about refined records. A channel alone need not determine their reward. The mean-error objective is representation independent, as needed for the closure argument below.

\subsection{Concavity under a single local measurement}\label{app:max}
We verify separate concavity of $F/W$ on the disks. Vary site $i$, put $\beta=\lambda p_i$, $r=|z_i|$, $X=\Re Z$, $Y=\Im Z$ and $T_0=1-X$. Inside the cap $r<1-\beta$ only $-BG$ varies, and is concave. Elsewhere use $x_i=(1-r)/\beta$, and write $B_i,B_{ii}$ for its derivatives. The derivative in $x_i$ holding $Z$ fixed is
\[
 D_i=B_i R+\lambda(V_i-p_iB)+\eta\lambda f'(x_i)
 \ge B_iR+\eta\lambda .
\]
Thus at $r=1-\beta$ the outward radial slope jumps down by $D_i/\beta$ (using the annulus derivative). When $x_i$ becomes the minimum the new outward slope contribution is $-P'(x_i)R/\beta\le0$.

In the smooth annulus use orthonormal radial and tangential directions, scaling the radial direction by $\beta$. In the negative Hessian discard the positive semidefinite term $B\nabla^2G$ in these scaled coordinates. The remaining diagonal entries and absolute off-diagonal entry are
\begin{equation}\label{eq:maxmatrix}
 -B_{ii}R-\lambda V_{ii}+\eta\lambda
       +2\beta B_i[1-(X+Y^2)/r],\qquad
 D_i/(\beta r),\qquad B_i |Y|(1-X)/r .
\end{equation}
Here $\partial_r Z=Z/r$ and the unit tangential derivative is $iZ/r$. For $B_i=0$ the matrix is positive semidefinite. Otherwise $-B_{ii}\ge2\eta$. As $Y^2\le2T_0$, the negative part of the last radial term is $O(\lambda(T_0+\lambda))=o(R)$. Thus the radial entry is at least $\eta R$. The squared off-diagonal divided by the diagonal product is at most
\[
 C_\eta\frac{B_i^2 T_0^3}{R(1+B_iR/\lambda)}
 \le C'_\eta\frac{\lambda T_0^3}{(\lambda+T_0^2)^2}=O_\eta(\sqrt\lambda).
\]
The piecewise Lipschitz partials and downward slope jumps give concavity on lines. The local averaging argument of Appendix~\ref{sec:maxoverlap} now applies.

\paragraph{Closure and refinement.}
Refine the protocol into product Kraus records with fixed output registers and a success flag. For convergence in diamond norm of the channels with fixed output and binary flag, normalize each local Kraus factor to unit Frobenius norm and use the product of the squared norms as the mass of the record. The total mass is $2^n$ by completeness. The normalized tuples and flags form a compact space. A weakly converging subsequence of these measures represents the limiting instrument, since the matrix elements of each branch map are continuous. The test is homogeneous in the local effects and continuous even at $w_i=0$ by the prefactor $W$. Thus its integrated budget passes to the limit, as does the budget for $p_-$. A pure exact success output forces almost every positive success record to have that same ray. For a mixed output we use the conditional mean of the record infidelities. This argument requires no selected Kraus representation of the limiting channel in advance.

\subsection{Geometry of an accurate W record}\label{app:affine}

Here $p$ denotes the probability of a single record. For the mean constraint, errors $\varepsilon_\omega>3\varepsilon$ have negative score. We thus need only $\varepsilon_\omega\le3\varepsilon$.

Normalize the two-term tensor $Y$ by $\langle T|Y\rangle=1$, so $\|Y-T\|^2=\varepsilon_\omega/(1-\varepsilon_\omega)$ at actual error $\varepsilon_\omega$. Use \eqref{eq:chart} with the singles vector now $h+\beta$, $\langle h,\beta\rangle=0$, and denote the vacuum by $a_0$ instead of $a$. The slice argument still applies since the limiting off-diagonal entries are nonzero. Equivalently, apply fixed invertible diagonal maps to reduce the limiting tensor to the unweighted one. The quadratic error is now
\[
 |a_0|^2+\|\beta\|^2+\sum_{i<j}|h_i m_j+h_j m_i|^2+A_3s^2.
\]
It is positive definite since $m_i/h_i+m_j/h_j=0$ for every pair forces $m=0$. Thus $\xi=(a_0,\beta,m)$ and $s$ are $O(p_0)$ for $\varepsilon_\omega\le3\varepsilon$. At $\xi=0$ the squared distance is $A_3s^2+O(s^4)$ by odd parity. Its gradient in $\xi$ is $O(s^2)$ there, since there is no mixed quadratic term with $s$. Uniform positive curvature in $\xi$ and completion of the square give
\[
 \|Y-T\|^2\ge A_3s^2-O(s^4),\qquad
 t=s/p_0,\qquad t^2\le \varepsilon_\omega/\varepsilon+O(p_0^2).
\]
\paragraph{Local overlaps determine phase sensitivity.}
Let $\rho=p/p_-$ for the same product record on the two GHZ phases. For any such record with $0<\rho<1$, put $\ell_i=-\log |z_i|$. Since $p_\pm=D_{\rm col}\pm W\Re Z$ with $p_+=p$,
\[
 2\operatorname{arctanh}\rho-\sum_i\ell_i
 =\log(D_{\rm col}/W)-\log(-\cos\arg Z)\ge0.
\]
The first term measures imbalance between the product columns, and the second measures departure from destructive interference. Near a W state the inequality is tight to relative order $\varepsilon_\omega$, even though each site's share can vary by order $\sqrt{\varepsilon_\omega}$.
\begin{equation}\label{eq:phaseoverlap}
 \frac{\ell_i}{2\operatorname{arctanh}\rho}=p_i+O(\sqrt{\varepsilon_\omega}),\qquad
 \frac{\sum_i\ell_i}{2\operatorname{arctanh}\rho}=1-O(\varepsilon_\omega).
\end{equation}

To see the cancellation, take the preceding estimates at tolerance $\varepsilon_\omega$ itself. Write $u_i=h_i+\beta_i-a_0m_i$ and $z_i^\pm=m_i\pm\sqrt s\,u_i$ for the two slopes. The squared overlap has numerator $|1+\overline{z_i^+}z_i^-|^2$ and denominator $(1+|z_i^+|^2)(1+|z_i^-|^2)$. Their difference is $4s|u_i|^2$, so
\[
 \ell_i=\operatorname{arctanh}
 \frac{2s|u_i|^2}{1+2|m_i|^2+|z_i^+z_i^-|^2}
 =2s\big(|u_i|^2+O(\varepsilon_\omega)\big).
\]
The linear perturbation cancels in the sum, since $\langle h,\beta\rangle=0$ gives $\sum_i|u_i|^2=1+O(\varepsilon_\omega)$. Also $\rho=s\|Y\|^2/\|L\|^2=s(1+O(\varepsilon_\omega))$ by \eqref{eq:chart}, because $L$ has vacuum amplitude one and its other entries are $O(\sqrt{\varepsilon_\omega})$. This proves \eqref{eq:phaseoverlap}.

In general \eqref{eq:phaseoverlap} bounds each nonnegative term in the gap by $O(s\varepsilon_\omega)$. Using $2D_{\rm col}=p+p_-$ gives the estimates needed below, uniformly even for $t=s/p_0\to0$,
\begin{equation}\label{eq:wchart}
 \begin{aligned}
 1-|z_i|&=2p_i s(1+O(p_0)),&
 p_-/p&=(1+O(p_0^2))/s,\\
 W/p&=(1+O(p_0))/(2s),&
 (D_{\rm col}-W)/p&=O(\varepsilon_\omega),\qquad (\Im Z)^2=O(s\varepsilon_\omega).
 \end{aligned}
\end{equation}

\paragraph{Only records near the error limit are tight.}
Use $v=\min_i x_i=\min\{1,(t/\tau)(1+O(p_0))\}$, $B=P(v)$ and $J=dB-V$. Since all $x_i$ are comparable, $V$ is Lipschitz with $V(0)=0$ and $P(v)\ge v$, we have $J=O_\eta(B)$ even as $t\to0$. Dropping positive regularizers, substituting $W(1-\Re Z)=p_--(D_{\rm col}-W)$ and using \eqref{eq:wchart} give
\begin{equation}\label{eq:intdisk}
 \frac{p_0 F}{p}\ge\frac{B-\tau p_0 J+O_\eta(p_0^2 B)}t,\qquad
 J\to L_\eta\quad\text{as }t\to1,\ p_0\to0 .
\end{equation}
This implies \eqref{eq:affinew} uniformly.

Indeed $B/t$ stays bounded. On any subsequence with limiting $t\ne1$ the leading inequality has strict slack. For the mean use $P'(0)>3/2$, $P(t)-H(t)=\eta t(1-t)^2/2$ inside $(0,1)$ and $1-H(t)=(t-1)^2(t+2)/2$ above one, together with $t^2\le \varepsilon_\omega/\varepsilon+O(p_0^2)$. For recordwise errors use $P(v)\ge v$ and $\tau<1$. At $t\to1$ the mean profile has $P'(1)=0$, so $B=P(\min\{1,t\})+o(p_0)$ and $B/t\ge g(\varepsilon_\omega)-o(p_0)$. For recordwise errors $v=1$ eventually and $t\le1+O(p_0^2)$. In both cases $B/t\to1$, proving the claimed first correction.

\Needspace{9\baselineskip}\section{The weighted W threshold}\label{app:weightedw}
\noindent\textbf{Notation.} The population $p_i$ is fixed, whereas $p$ denotes a record probability. The profile $H$ encodes the accuracy requirement. We perturb it to $P$ for the converse.

\begin{boxtheorem}[Conversion cost for weighted W states]\label{thm:weightedw}
Fix $\ket{W(\mathbf p)}$ as in Appendix~\ref{sec:Wmain}. Use one fresh $\Gamma_2$ per attempt with only classical memory across failures. As the infidelity bound $\varepsilon\downarrow0$, the excess $\NL-\NS$ depends in the limit only on $p_{\max}=\max_i p_i$.

For $p_{\max}\le1/2$ the limit is $3/8$ for mean error and $1/2$ for recordwise error. Above $1/2$ both decrease strictly with $p_{\max}$ as in \eqref{eq:weightloss}. The mean-error converse extends to the LOCC closure.
\end{boxtheorem}

\paragraph{Exact dependence on the weights.}
Set $a=\max\{1/2,p_{\max}\}$ and $b=1-a$. Then $\NS=1/p_0+O(p_0)$ and $\NL-\NS\to\Lambda_H(a)$, where
\begin{equation}\label{eq:weightloss}
 \Lambda_H(a)=\int_0^1\!\!\int_0^1
 \min\{aH'(v_L),bH'(v_D)\}\,dv_L\,dv_D,\quad
 H(t)=\begin{cases}
 (3t-t^3)/2 &\text{mean},\\
 t &\text{recordwise}.
 \end{cases}
\end{equation}
Equivalently, the optimal LOCC success probability is $p_0-\Lambda_H(a)p_0^2+o(p_0^2)$. Equation~\eqref{eq:weightloss} gives the curves in Fig.~\ref{fig:conversion}(b). The step budgets in Fig.~\ref{fig:conversion}(c) follow from Appendix~\ref{app:path}.

\paragraph{Comparison with geometric entanglement.}
Write $G_* =1-E_G$ for the maximum squared product overlap \cite{wei}. We recall the threshold of Ref.~\cite{tam} and give a short argument for strictness. A single-site Schmidt cut and the product vector $\ket{1_i}$ give $G_*=p_{\max}$ when $p_{\max}\ge1/2$. The same cut argument gives $G_*=1/2$ for the GHZ input. For $p_{\max}<1/2$ any product with a site fixed at $\ket1$ gives at most $p_{\max}$. Otherwise align phases and write the local factors as normalized $\ket0+t_i\ket1$. At a maximum all $t_i>0$, since increasing a zero coordinate gives a positive first derivative of the overlap. Put $L=\sum_i\sqrt{p_i}t_i$. Stationarity gives $\sqrt{p_i}/L=t_i/(1+t_i^2)$. Hence $y_i=t_i^2/(1+t_i^2)$ sum to one and
\[
 G_*=\frac{\prod_i(1-y_i)}{\sum_i y_i(1-y_i)}<\frac12 .
\]
Indeed for independent events of probabilities $y_i$ the probability of none is strictly below $1-\sum_i y_i+\sum_{i<j}y_iy_j$ since triple intersections occur. Thus $a=\max\{1/2,G_*\}$ for the W target. Equation~\eqref{eq:weightloss} gives the minimum of the two geometric entanglements for recordwise error and a function of that minimum for mean error. This uses the conversion theorem. Monotonicity of $E_G$ alone would only bound the probability by a constant.

\subsection{Parity measurement and recovery}\label{app:local}
Absorb the phases of $h_i$ into the local bases. Define the two product vectors
\[
 \ket{B_\pm(s)}=\bigotimes_i(\ket0\pm\sqrt{p_i s}\ket1).
\]
Their half-sum $\ket E$ contains even excitation numbers and their half-difference $\ket O$ contains odd ones. The single-excitation part of $\ket O$ is $\sqrt s\ket{W(\mathbf p)}$. The first unwanted terms have three excitations and squared norm $A_3 s^3$. Thus the normalized odd state has infidelity $A_3 s^2+O(s^4)$, which reaches $\varepsilon$ at $s=p_0+O(p_0^3)$.

At each site the sign $\sigma=\pm1$ labels the two Kraus operators
\begin{equation}\label{eq:parityK}
 K_{i,\sigma}=\frac{1}{\sqrt{2(1+p_i s)}}
 \begin{pmatrix}1&\sigma\\ \sqrt{p_i s}&-\sigma\sqrt{p_i s}\end{pmatrix}.
\end{equation}
The two effects sum to the identity. For a string of signs the unnormalized output is $2^{(1-n)/2}/\sqrt{\prod_i(1+p_i s)}$ times $\ket O$ for negative sign product or $\ket E$ for positive sign product. Thus the total odd probability is $\|O\|^2/\prod_i(1+p_i s)=s-s^2+O(s^3)$.

On the even outcome, site $i$ can use the contraction
\begin{equation}\label{flipfilter}
 L_i=\ket0\bra1+p_i s\ket1\bra0,\quad
 L_i\ket E=\sqrt{p_i s}\ket O .
\end{equation}
Indeed $L_i\ket{B_\pm(s)}=\pm\sqrt{p_i s}\ket{B_\pm(s)}$. The conditional success probability is $p_i s\|O\|^2/\|E\|^2=p_i s^2+O(s^4)$. The complementary operator $\sqrt{1-(p_i s)^2}\ket0\bra0$ disentangles site $i$ on failure.

\paragraph{Weak measurements.}
Write $su_i$ for the setting at site $i$, with the relative setting $u_i$ initially one. At setting $u$ the normalized directions proportional to $\ket0\pm\sqrt{p_i s u}\ket1$ have overlap $R_i(u)=(1-p_i s u)/(1+p_i s u)$. For a subsequent update write $E(r)$ for the matrix with unit
diagonal and off-diagonal entries $r$. Site $i$ can lower its setting to $u'<u$ with unchanged sign or reverse its sign at $v=\min_{j\ne i}u_j$. The scalar condition $R_i(u)=(1-\gamma)R_i(u')-\gamma R_i(v)$ gives the Gram decomposition
\begin{equation}\label{eq:recycle}
 E(\sigma R_i(u))=(1-\gamma)E(\sigma R_i(u'))+\gamma E(-\sigma R_i(v)).
\end{equation}
Compose the new column maps, scaled by the square roots of the two weights,
with the inverse of the current column map on the right, stripping off the scalar already accumulated on the record. This realizes a complete local
instrument whenever $u>0$. A site already at zero need never move again.
\paragraph{Success probability and infidelity.}
A common odd outcome at $u$ has error $A_3 s^2 u^2+O(s^4)$. Initially all parties measure at $u=1$. The odd probability is $(1-\prod_i R_i(1))/2=s-s^2+O(s^3)$. If instead the last party $i$ filters directly for odd parity, the probability is $(1-\prod_j R_j(1))/(1+R_i(1))=s-(1-p_i)s^2+O(s^3)$.

On even parity decrease one setting from $u$ to $u'<u$, offering a sign flip at a possibly different setting $v$. Split the current Gram as in \eqref{eq:recycle}, with weights $1-\gamma,\gamma$ on same sign at $u'$ and opposite sign at $v$. Then
\[
 \gamma=\frac{R_i(u')-R_i(u)}{R_i(u')+R_i(v)}
   =p_i s(u-u')+O(s^2).
\]
The weights here multiply Gram matrices and need not equal physical outcome probabilities. Choose $v$ to be the minimum of the other current settings. On a flip filter all others down to $v$ without changing their signs. The required scalar at site $j$ with setting $w\ge v$ is $(1+R_j(w))/(1+R_j(v))=1-O(s)$ by simultaneous diagonalization. Stop on failure of such a filter. On success the common odd output contributes probability $s^2 p_i(u-u')v+O(s^3)$, including the initial even weight $1/2$, previous no-flip weights $1-O(s)$ and interference $1-\prod_j R_j(v)=2sv+O(s^2)$. At $v=0$ declare failure. All measurements use the original copy.

For any fixed finite schedule ending at zero, sum over its steps and put $\Delta_\ell=p_i(u-u')$ and $v_\ell=v$ at step $\ell$. The total probability is $s-s^2+s^2\sum_\ell\Delta_\ell v_\ell+O(s^3)$. Its mean error is
\[
 A_3 s^2[1-s\sum_\ell\Delta_\ell v_\ell(1-v_\ell^2)+O(s^2)] .
\]
Solving for equality to $\varepsilon$ near zero gives $s=p_0+\tfrac12 p_0^2\sum_\ell\Delta_\ell v_\ell(1-v_\ell^2)+O(p_0^3)$. For the recordwise constraint use the exact parity setting at error $\varepsilon$, since error increases with setting. With $H$ from Eq.~\eqref{eq:cycling}, the resulting probability in both cases is
\begin{equation}\label{schedule}
 p_{\rm sched}=p_0-p_0^2(1-\sum_\ell\Delta_\ell H(v_\ell))+O(p_0^3).
\end{equation}
Take the small-error limit at fixed schedule first. In one cycle each site moves from $v$ to $v-d$ in turn, so $\sum_{\ell\text{ in cycle}}\Delta_\ell=d$ and $v_\ell\in[v-d,v]$. The coefficient of $s^2$ in the recovered probability for this cycle is $vd+O(d^2)$. As the mesh tends to zero the sum in Eq.~\eqref{schedule} converges to $\int_0^1 H(v)\,dv$.

\subsection{Optimal order of the measurements}

For $a>1/2$ use the relative settings $v_D$ and $v_L$ of Eq.~\eqref{loss}. Descend from $(1,1)$ to $(0,0)$ with $v_D\le v_L$. A step of the dominant site earns $a H(v_L)(-dv_D)$. A step of the rest, performed one party at a time, earns $b H(v_D)(-dv_L)$ since their new setting is at least $v_D$. Each infinitesimal rectangle contributes $aH'(v_L)$ if its $v_D$ level is passed first, and $bH'(v_D)$ otherwise, per unit area. This follows by integrating $H'$ from zero to the other current setting.

To realize the larger value, divide each axis into equal intervals. Merge the two descending lists of steps by increasing keys $H'(v_D)/a$ and $H'(v_L)/b$ at interval midpoints, giving the dominant site priority at ties. The lists are individually ordered and each dominant step precedes the corresponding light step. Thus $v_D\le v_L$ throughout. The error of midpoint integration vanishes by uniform continuity. The limiting gain is the integral of the maximum, and the integral of the sum is one. At $a=1/2$, half the integral of $\max\{H'(v_L),H'(v_D)\}$ equals $\int H$ by splitting the square at the diagonal. This proves attainability for all weights.

\subsection{Pairing the sites for the converse}
We apply Lemma~\ref{lem:max}. Choose $c_{ij}\ge0$ with $c_{ii}=0$ and row sums $p_i$. When $p_{\max}\le1/2$, partition a circle of circumference one into arcs $I_i$ of lengths $p_i$. Take $c_{ij}$ to be the length of $I_i\cap(I_j+1/2)$ modulo one. The half-turn is an involution and each arc overlaps its own image only on a null set. Otherwise label the dominant site 1 and take $c_{1j}=ap_j/b$, $c_{j1}=p_j$ for $j>1$ and zero elsewhere. For the regularized profile $P$ in Appendix~\ref{sec:maxoverlap} set
\begin{equation}\label{eq:wpair}
 V(x)=\sum_{i<j}\int_0^{x_i}\!\int_0^{x_j}
     \max\{c_{ij}P'(v),c_{ji}P'(u)\}\,dv\,du .
\end{equation}
The integrand is Lipschitz and nonincreasing in each coordinate (Fig.~\ref{fig:pair}). Hence $V$ is separately concave with Lipschitz partial derivatives, and $V_i\ge\sum_{j\ne i}c_{ij}P(x_j)\ge p_i B$. At $\one$ the integral of the sum of the two entries over all pairs is one. Thus $1-V(\one)$ integrates their minimum. For the symmetric array $\sum_{i<j}c_{ij}=1/2$. For the dominant site each pair contributes $p_j/b$ times the integral for weights $(a,b)$. In both cases this is \eqref{eq:weightloss} with $P$ replacing $H$. Sending $\eta$ to zero proves the converse, including the equal-weight case of the Letter.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small\sffamily,>=Stealth]
\fill[QPcutIce] (0,0)--(3,0)--(3,3)--cycle;
\fill[QPoat] (0,0)--(0,3)--(3,3)--cycle;
\draw[QPedge] (0,0) rectangle (3,3);
\draw[QPfocus] (0,0)--(3,3);
\draw[->] (0,0)--(3.3,0) node[right] {$u$};
\draw[->] (0,0)--(0,3.3) node[above] {$v$};
\node[QPbronze] at (.87,2.23) {$P'(u)$};
\node[QPfocus] at (2.16,.68) {$P'(v)$};
\draw[dashed,QPfocus] (2.55,0)--(2.55,3);
\node[anchor=west,align=flush left,text width=9.4cm] at (4.1,1.52) {With $c_{ij}=c_{ji}>0$, divide the integrand by this common weight. Since $P'$ decreases, the smaller coordinate selects the larger derivative.\\[5pt]Along the dashed line, integration up to $x_j$ gives at least $\int_0^{x_j}P'(v)\,dv=P(x_j)$.};
\end{tikzpicture}
\caption{\textbf{One pair in the overlap bound.} The slice estimate accounts for a change at site $i$. For unequal weights the dividing curve moves, but the maximum still dominates $c_{ij}P'(v)$ everywhere.}\label{fig:pair}
\end{figure}
\paragraph{Cost at the population threshold.}
For the linear profile the integral is $b$. For the cubic, integrate the area where both $a(1-x^2)$ and $b(1-z^2)$ exceed $t$. This gives
\[
 \Lambda_H(a)=\frac32\int_0^b\sqrt{1-\frac{t(1-t)}{ab}}\,dt .
\]
At $a=b=1/2$ the integrand is $1-2t$, giving $3/8$. As $a$ increases, both $b$ and $ab$ decrease, so the area strictly decreases.

\paragraph{Behavior above the threshold.}
In the preceding area formula, take $a>1/2$ and $b=1-a$. Substituting $t=bs$ gives $\Lambda_H(a)/b\to1$ as $a\to1$ by dominated convergence. For $\Delta=a-1/2>0$, substituting $u=1/2-t$ gives
\[
 \Lambda_H(a)=\frac38-\frac{3\Delta^2}{4\sqrt{ab}}
 \log\frac{1/2+\sqrt{ab}}{\Delta}.
\]
Thus the recordwise cost falls by $\Delta$ while the mean cost initially falls only as $\tfrac32\Delta^2\log(1/\Delta)$.

\section{Error moments and convex penalties}\label{app:penalty}
A penalty assigns a cost to the relative error of each successful outcome. The constraint is imposed on the complete refined record, including classical randomization. Let $y=\varepsilon_\omega/\varepsilon$, $d_\phi=\phi'(1)\ge1$ and
\begin{equation}\label{eq:penprofile}
 g_\phi(y)=1+\frac{1-\phi(y)}{2d_\phi},\qquad H_\phi(t)=t g_\phi(t^2).
\end{equation}
We use this expression for $H_\phi$ also at $t>1$ in the terminal comparison. The symbol $g(\varepsilon_\omega)$ in the preceding mean calculation corresponds to $g_\phi(\varepsilon_\omega/\varepsilon)$ at $\phi(y)=y$.

\begin{boxtheorem}[Cost for convex penalties]\label{thm:penalty}
Fix $n\ge3$ and a population vector with positive entries. Let $\phi:[0,\infty)\to[0,\infty)$ be convex with $\phi(0)=0$, $\phi(1)=1$, continuously differentiable on $[0,\infty)$ and twice continuously differentiable on $(0,\infty)$. Suppose $\phi'(y)>0$ for $y>0$ and $y\phi''(y)$ is bounded near zero. For the conditional bound $\EE[\phi(\varepsilon_\omega/\varepsilon)\mid\mathrm{success}]\le1$,
\[
 \ps=p_0+O(p_0^3),\qquad
 \pLOCC=p_0-\Lambda_{H_\phi}(a)p_0^2+o(p_0^2),
\]
with $\Lambda_{H_\phi}(a)$ the integral in Eq.~\eqref{eq:weightloss}. Thus Eq.~\eqref{eq:delivery} gives the claimed limiting excess.
\end{boxtheorem}

\begin{proof}
Jensen's inequality implies conditional mean error at most $\varepsilon$. The SEP construction for the hard constraint is feasible as well. The two endpoint bounds therefore give the SEP expansion.

\paragraph{The schedule.}
For fixed finitely many steps set $s=p_0+\beta p_0^2$. The initial success has probability $s-s^2+O(s^3)$ and relative error $1+2\beta p_0+O(p_0^2)$. A later success at common setting $v$ has probability $s^2 d v+O(s^3)$ and relative error $v^2+O(p_0)$, where $d=p_i(u-u')$ for that step. These estimates follow from the Gram decompositions in Eq.~\eqref{eq:recycle}. The later successes have total conditional weight $p_0\sum d v+O(p_0^2)$. Hence
\[
 \EE[\phi(y)\mid\mathrm{success}]
 =1+p_0\left[2d_\phi\beta-\sum d v(1-\phi(v^2))\right]+o(p_0).
\]
Taking $\beta$ strictly below the zero of the bracket gives admissible protocols. Approaching that zero recovers Eq.~\eqref{schedule} through second order. Equivalently the implicit function theorem applied to $s/p_0$ at $(p_0,s/p_0)=(0,1)$ gives equality in the constraint since the derivative in $s/p_0$ is $2d_\phi$. For a fixed schedule the probabilities divided by $p_0$ and the relative errors extend smoothly there after zero-setting failures are omitted.

\paragraph{Ordering the steps.}
Write $H=H_\phi$. Direct differentiation yields
\[
 H(0)=0,\quad H(1)=1,\quad H'(1)=0,\quad
 H''(t)=-\frac{3t\phi'(t^2)+2t^3\phi''(t^2)}{d_\phi}.
\]
The last expression tends to zero at the origin and is strictly negative on $(0,1]$. Thus $H'$ is Lipschitz and strictly decreasing on $[0,1]$. This is sufficient for the construction in Appendix~\ref{app:weightedw}. The simultaneous descent or the ordered merge attains $1-\Lambda_H(a)$ in the limit of fine schedules. To obtain a family of finite protocols one may first select a schedule to any fixed precision and then take $p_0$ sufficiently small for that schedule. A diagonal choice lets the precision tend to zero.

\paragraph{The upper bound for a score.}
We record the stronger estimate needed when varying the accuracy penalty. For any family of finite-round LOCC instruments with success probability $O(p_0)$,
\begin{equation}\label{eq:scorebd}
 \sum_\ell r_\ell g_\phi(y_\ell)
 \le p_0-\Lambda_H(a)p_0^2+o(p_0^2),
 \qquad y_\ell=\varepsilon_\ell/\varepsilon ,
\end{equation}
where the sum is over refined successes with probabilities $r_\ell$. We impose no constraint on the expected penalty in this estimate. To prove it, first use the tangent inequality $\phi(y)\ge1+d_\phi(y-1)$. It implies
\[
 g_\phi(y)\le(3-y)/2,\qquad
 t\le H(t)\le(3t-t^3)/2<2t-t^2\quad(0<t<1).
\]
In particular only $y\le3$ can contribute positively. For $t>1$ the cubic upper bound continues to hold and is strictly below one.

Use $\tau=1$ and $\lambda=2p_0$ in Appendix~\ref{sec:maxoverlap}, and set $P(t)=(1-\eta)H(t)+\eta(2t-t^2)$ on $[0,1]$. The pairing potential \eqref{eq:wpair} has Lipschitz partial derivatives and meets \eqref{eq:max} since $P$ is increasing and concave. The proof at \eqref{eq:maxmatrix} uses the uniform bounds on $P'$ and $-P''\ge2\eta$ wherever a minimum coordinate varies. Its radial and tangential estimates therefore hold with constants depending on the fixed penalty. The root bound in Eq.~\eqref{eq:affinew} holds with $L_\eta=1-V(\one)$ and $L_\eta\to\Lambda_H(a)$.

At a positive-score terminal record Eq.~\eqref{eq:wchart} gives the same geometry as before. In particular $t=s/p_0$ satisfies $t^2\le y+O(p_0^2)$, so $g_\phi(y)\le g_\phi(t^2)+O(p_0^2)$ by monotonicity and the bounded derivative on a compact interval. For $v=\min_i x_i=\min\{1,t[1+O(p_0)]\}$ the leading term $P(v)/t$ in Eq.~\eqref{eq:intdisk} strictly exceeds the limiting required score away from $t=1$. At $t\to0$ use $P'(0)>g_\phi(0)$. For interior $t$ use $P(t)>H(t)$, and for $t>1$ use $H(t)<1$. If $t\to1$, then $P'(1)=0$ gives $P(v)=P(\min\{1,t\})+o(p_0)$. Thus $P(v)/t\ge g_\phi(y)-o(p_0)$ and the correction $J$ in Eq.~\eqref{eq:intdisk} tends to $L_\eta$. This proves the terminal estimate in Eq.~\eqref{eq:affinew} with the new score. Summing, using the $O(p_0)$ success bound, and sending $p_0$ and then $\eta$ to zero gives Eq.~\eqref{eq:scorebd}. For feasible instruments the left side dominates the success probability. The SEP bound supplies the required $O(p_0)$ estimate.
\end{proof}

\paragraph{Evaluation for the moments.}
For $a=b=1/2$, integration over the two triangles of the unit square gives
\begin{equation}\label{eq:penvalue}
 \Lambda_{H_\phi}(1/2)=1-\int_0^1 H_\phi(t)\,dt
 =\frac12-\frac{1-\int_0^1\phi(y)\,dy}{4\phi'(1)}.
\end{equation}
For $\phi(y)=y^q$ this gives Eq.~\eqref{moment}. At any fixed $a$, $H'(t)=(1+1/(2q))(1-t^{2q})$ tends to one almost everywhere and is bounded by $3/2$. Dominated convergence in Eq.~\eqref{eq:weightloss} therefore gives $\lim_{q\to\infty}\Lambda_{H_\phi}(a)=b$ for $\phi(y)=y^q$. This limit follows the small-error limit at each fixed $q$.
\section{Depth of local protocols}\label{app:path}

Fix the positive populations and count one local instrument as one step, irrespective of its number of outcomes. Let $D$ be the number of steps on a physical run of one attempt, with $D_{\max}$ the longest path and $\bar D=\mathbb E_{\mathrm{GHZ}} D$. For fixed $0<\gamma<1$, the $\gamma$-quantile is the smallest $h$ with $\Pr_{\mathrm{GHZ}}(D\le h)\ge\gamma$. Unitaries can be absorbed in subsequent instruments or output corrections. We use refined trees. Private outcomes can be recorded without changing the choices made later, and a final local trace can be refined in at most $n$ additional steps. This convention has no effect on the orders below.

The next estimate treats the recordwise bound and every fixed penalty of Theorem~\ref{thm:penalty}. It includes the conditional mean by taking $\phi(y)=y$. Throughout the proof the full tree, including any random choice of strategy, is sampled on the GHZ input.
\begin{boxtheorem}[Excess cost at bounded depth]\label{thm:depth}
Let $p_h$ be the supremal admissible success probability with a budget $h$ on $D_{\max}$, $\bar D$, or a fixed $\gamma$-quantile of $D$. Use $\Lambda=\Lambda_H(a)$ from Eq.~\eqref{eq:weightloss}, with $H(t)=t$ for the recordwise bound and $H=H_\phi$ for a smooth penalty.
If $p_{\max}<1/2$ set $\nu=1$ for both criteria. If $p_{\max}\ge1/2$ and the penalty is smooth set $\nu=2$. In these cases, for all sufficiently large fixed $h$,
\begin{equation}\label{eq:pathbounds}
 \frac{c}{(h+1)^\nu}
 \le \liminf_{p_0\to0}\left(\frac{p_0-p_h}{p_0^2}-\Lambda\right)
 \le \limsup_{p_0\to0}\left(\frac{p_0-p_h}{p_0^2}-\Lambda\right)
 \le \frac{C}{h^\nu}.
\end{equation}

The positive constants may depend on the target, the penalty and the chosen quantile. If $p_{\max}\ge1/2$ under recordwise error, the excess over $\Lambda$ tends to zero already at $h=n$.
\end{boxtheorem}

\paragraph{Curvature for a fixed penalty.}
For a smooth penalty use $\tau=1$, $g(\varepsilon_\omega)=g_\phi(\varepsilon_\omega/\varepsilon)$ and $P=(1-\eta)H_\phi+\eta(2t-t^2)$ in the test of Appendix~\ref{sec:maxoverlap}. Appendix~\ref{app:penalty} proves the terminal estimate \eqref{eq:affinew} for this choice. For both depth estimates we use the bounds below, uniform in $0<\eta<1/4$.
\begin{equation}\label{eq:depthsmooth}
 P'(1)=0,\qquad P'(1/2)\ge3/4,\qquad
 \inf_{1/2\le t\le1}[-P''(t)]\ge c_\phi>0,\qquad
 \sup_{0\le t\le1}|P''(t)|\le C_\phi.
\end{equation}
Indeed $H_\phi'(t)=1+(1-\phi(t^2))/(2d_\phi)-t^2\phi'(t^2)/d_\phi\ge1-t^2$ on $[0,1]$. The second derivative computed in Appendix~\ref{app:penalty} is bounded on the full interval and strictly negative on $[1/2,1]$, where $\phi'(t^2)\ge\phi'(1/4)>0$. The regularization preserves the displayed bounds. For the recordwise criterion use $\tau=1-\eta$ and the linear $H$ throughout.
To compare paths of different lengths we retain a quantitative remainder at each measurement.

\subsection{A local inequality with a remainder}
Use $P,B,\lambda,F$ from Appendix~\ref{sec:maxoverlap}, with the choice of $V$ specified below. We construct a progress variable $\zeta(x)\in[0,L]$, zero at the root, with $L>0$ fixed. Put $k=\nu+1$. For each one-site split, including the missing weight at zero overlap as a terminal dummy child, we will have
\begin{equation}\label{eq:edge}
 F_{\rm parent}\ \ge\ \sum_j F_j+
 \lambda c_0\sum_j W_j [\zeta_j-\zeta_{\rm parent}]_+^k .
\end{equation}
All constants in the remainder can be chosen independently of $0<\eta<1/4$, with $p_0$ sufficiently small at fixed $\eta$. We also require $V(x)\ge c_0(L-\zeta(x))^k$. We may decrease $c_0$ throughout.

Freeze the parent value $\zeta_0$ and all coordinates except the acting coordinate $i$. In the test for this split use $\widetilde V=V+c_0 \mathcal R$ with a correction satisfying
\[
 \mathcal R(x_i^{\rm parent})=0,\qquad \mathcal R(x_i)\ge[\zeta(x)-\zeta_0]_+^k.
\]
It suffices that $\widetilde V$ remain concave with $\partial_i\widetilde V\ge p_i B$ along this coordinate. The disk Hessian argument of Appendix~\ref{app:max} uses just these two properties and allows downward jumps of slope. Jensen's inequality for the modified test gives Eq.~\eqref{eq:edge}, since the test is unchanged at the parent and increases by $\lambda W_j c_0 \mathcal R$ at each child. The root and terminal estimates use the original test.

\paragraph{Quadratic loss when $p_{\max}<1/2$.}
With $m=\min_i x_i$ and $d=\sum_i p_i x_i$ (denoted by $u$ and $\bar x$ in the Letter), use the regularized version of Eq.~\eqref{easy},
\begin{equation}\label{eq:simpleV}
 V=P(m)(d-m)+\int_0^m P(t)\,dt .
\end{equation}
It has the required endpoint values $V(0)=0$ and $V(\one)=\int_0^1 P$. When the varying coordinate is above the minimum, $V_i=p_iB$ and $V_{ii}=0$. When $x_i=m$ is the unique minimum,
\[
 V_i-p_i B=P'(m)(d-m),\qquad
 -V_{ii}=(1-2p_i)P'(m)-(d-m)P''(m).
\]
The slopes jump down on leaving this region as $x_i$ increases. Take $L=1/2$ and $\zeta=[L-m]_+$. On $\zeta>\zeta_0$, $x_i$ is the unique minimum, $P'(m)\ge 1/2$, and all other coordinates are at least $m+(\zeta-\zeta_0)$. Thus $V_i-p_iB\ge(1-p_{\max})(\zeta-\zeta_0)/2$ and $-V_{ii}\ge(1-2p_{\max})/2$. Choose $\mathcal R=[\zeta-\zeta_0]_+^2$. Both bounds absorb the derivatives of $c_0\mathcal R$ for sufficiently small $c_0$. Finally, $V\ge m^2/2$ since $P(t)\ge t$.

For recordwise error one can take $L=1$, $\zeta=1-m$ and $c_0=(1-\eta)(1/2-p_{\max})$, since $P'\ge1-\eta$. For maximum and mean depth this gives the explicit lower constant $c=1/2-p_{\max}$ in \eqref{eq:pathbounds} after sending $\eta$ to zero.

\paragraph{Cubic loss for smooth penalties when $p_{\max}\ge1/2$.}
Label a largest site 1, set $a=p_{\max}$, $b=1-p_{\max}$, and use the dominant-site pairing of \eqref{eq:wpair} also at equality. With $\alpha_1=a$ and $\alpha_j=b$ for $j>1$, let
\[
 k_i(t)=P'(t)/\alpha_i,\qquad L=1/2,\qquad
 \zeta=\min\{L,\max_i k_i(x_i)\}.
\]
These decreasing functions determine the regularized ordering of Appendix~\ref{app:weightedw}. In particular $k_i(1)=0$. The potential is
\[
 V=\sum_{j>1} a p_j\int_0^{x_1}\!\!\int_0^{x_j}
 \max\{k_1(u),k_j(v)\}\,dv\,du .
\]
If $\zeta<L$, every $x_i>1/2$ since $P'(1/2)>1/2$. This gives a uniform positive lower bound for $V$ on that region.

Consider $\zeta_0<\zeta<L$. Only the acting site can have passed $\zeta_0$, so $\zeta=k_i(x_i)$ and $k_j(x_j)\le \zeta_0$ for every neighbor $j$ of $i$ in the pairing. Put $\Delta=\zeta-\zeta_0$. For an edge of weight $w_{ij}=a p_j$ when $i=1$ (and the same weight in reverse), its contribution to $V_i$ is
\[
 w_{ij}\left[\int_0^{x_j} k_j(v)\,dv+
 \int_0^{x_j}[k_i(x_i)-k_j(v)]_+\,dv\right].
\]
The first terms sum to at least $p_iB$ since $\int_0^{x_j} k_j=P(x_j)/\alpha_j$ and $P(x_j)\ge B$. For a common Lipschitz bound $A\ge1$ on the keys, the second integrand is at least $\Delta/2$ on the final interval of length $\Delta/(2A)$ since $x_j>1/2$. Also $-k_i'(x_i)$ is bounded below by a positive constant for $x_i>1/2$. Differentiating the integral therefore gives
\[
 V_i-p_iB\ge c_1\Delta^2,\qquad -V_{ii}\ge c_2\Delta
\]
with $c_1,c_2>0$ independent of $\eta$ for the fixed target and penalty.

To absorb a cubic correction using only the derivatives in Eq.~\eqref{eq:depthsmooth}, measure the displacement in $x_i$. If $\zeta_0=L$ take $\mathcal R=0$. Otherwise define
\[
 x_* = k_i^{-1}(\zeta_0),\qquad x_L=k_i^{-1}(L),\qquad
 u=\min\{[x_*-x_i]_+,x_*-x_L\},\qquad \mathcal R=(Au)^3 .
\]
Both inverse values lie in $(1/2,1]$. The parent coordinate is at least $x_*$, and the other keys are at most $\zeta_0$. Hence $[\zeta-\zeta_0]_+=k_i(x_*-u)-k_i(x_*)$. By Eq.~\eqref{eq:depthsmooth} there is a constant $m_*>0$ such that
\[
 m_*u\le[\zeta-\zeta_0]_+\le Au .
\]
In particular $\mathcal R$ dominates the required cube. On $x_L<x_i<x_*$ its first two derivatives have magnitudes $3A^3u^2$ and $6A^3u$. The two bounds on $V$ therefore absorb the derivatives of $c_0\mathcal R$ for sufficiently small $c_0$. Outside this interval the correction is constant on each side. Its slope is continuous at $x_*$ and jumps down at $x_L$ as $x_i$ increases. This proves Eq.~\eqref{eq:edge} with $k=3$.

\subsection{From a path to the physical mean}
At every node use the auxiliary mass
\begin{equation}\label{eq:pathmass}
 Q=W(1+\Re Z)\le 2W,\qquad Q\le D_{\rm col}+W\Re Z .
\end{equation}
Here $D_{\rm col}=(\prod_i a_i+\prod_i b_i)/2$ as in Appendix~\ref{sec:maxoverlap}. The last expression is the physical reach probability. Including dummy children makes $Q$ exactly additive because both $W$ and $WZ$ then sum to their parent values. Its root value is one. A dummy child stops immediately. If the acting site has missing weight, the child takes exactly that weight times the other sites' factors and has $Z=0$. For every integer $j$, summing $Q$ over internal nodes at level $j$ gives $Q(D>j)\le\Pr_{\mathrm{GHZ}}(D>j)$. Hence the auxiliary path length is stochastically dominated by the physical one.

Let $A$ comprise real successes with positive score $g(\varepsilon_\omega)$. Then $Q(A)\le p_{\mathcal T}=O(p_0)$. On every other path, forward increments in $\zeta$, followed by $L-\zeta_{\rm end}$, sum to at least $L$. Their $k$th powers sum to at least $L^k/(D+1)^{k-1}$ by convexity. Telescope \eqref{eq:edge}, using $F\ge\lambda WV$ outside $A$ and $W\ge Q/2$ at every node. With $\nu=k-1$ this gives
\begin{align}
 F_{\rm root}-\sum_{\ell\in A}F_\ell
 &\ge \frac{\lambda c_0 L^k}{2}\,
 \mathbb E_Q\!\left[\frac{\mathbf1_{A^c}}{(D+1)^\nu}\right]\nonumber\\
 &\ge \frac{\lambda c_0 L^k}{2}\,
 \left(\mathbb E_{\mathrm{GHZ}}[(D+1)^{-\nu}]-p_{\mathcal T}\right).
\end{align}
The second line uses stochastic domination for a decreasing function. This argument applies to general outcome spaces by integration. The physical expectation is at least $(h+1)^{-\nu}$ under either a maximum or mean budget, by Jensen, and at least $\gamma(h+1)^{-\nu}$ under a quantile budget. Since $\sum_{\ell\in A}r_\ell g(\varepsilon_\ell)\ge p_{\mathcal T}$, substituting \eqref{eq:affinew} and taking $p_0\to0$ before $\eta\to0$ proves the lower bound with $c=L^k\liminf_{\eta\to0}c_0$ for the first two budgets and $\gamma$ times this value for quantiles. In particular every second-order optimal family has $D\to\infty$ in probability in these regimes.

\subsection{Matching schedules}
For $p_{\max}<1/2$ a uniform $K$-interval staircase in Appendix~\ref{app:weightedw} has $O_n(K)$ steps and a Riemann sum error $O(1/K)$ for either class of profiles. For recordwise errors and $p_{\max}\ge1/2$ the conditional final filter suffices. For smooth penalties and $p_{\max}\ge1/2$, use the ordered two-list construction of that appendix with $K$ equal intervals per axis. In a square of side $1/K$ it chooses the larger integrand at the center. The loss is zero off the squares meeting $aH'(v_L)=bH'(v_D)$. This monotone curve meets $O(K)$ squares, and the pointwise loss there is $O(1/K)$ by Lipschitz continuity. Hence the total loss is $O(K^{-2})$, also when $a=b$. Each list entry takes at most $n-1$ updates, with at most $n-1$ final filters. Taking $K$ proportional to $h$ within the depth budget proves \eqref{eq:pathbounds}. All expansions use fixed schedules before the depth limit. By Eq.~\eqref{eq:delivery}, subtracting the SEP cost from $1/p_h$ gives $(p_0-p_h)/p_0^2+o(1)$ for fixed sufficiently large $h$. Inverting the two bounds in \eqref{eq:pathbounds} gives Eq.~\eqref{eq:depthmain}.

For repeated attempts with classical adaptation, the mixture of Appendix~\ref{sec:Wmain} has $\bar D=T/N$, the ratio of total expected steps to expected copies. Hence the optimal expected step count per delivery is of order $h_\delta/p_0$ in the stated iterated limit. The same depth orders hold for synchronous stages of parallel instruments chosen from the previous public transcript. Each stage serializes into at most $n$ steps and each step takes at most one stage.

\subsection{Uniform targets and the number of sites}
For the mean and recordwise criteria, the dependence on $n$ can also be made explicit. For each fixed $n$ and a uniform target,
\[
 \frac{p_0-p_{\mathcal T}}{p_0^2}-\Lambda
 \ge c\,\EE_{\mathrm{GHZ}}\!\left[\frac1{1+3D/n}\right]-o(1),
 \qquad c=\begin{cases}1/96 &\text{mean},\\1/6 &\text{recordwise}.\end{cases}
\]
Write $\langle\cdot\rangle_T$ for the uniform average over triples. In \eqref{eq:simpleV} substitute $m_T=\min_{i\in T}x_i$ and $d_T=\sum_{i\in T}x_i/3$ to obtain $V_T$. Set $V=\langle V_T\rangle_T$. The endpoints are unchanged. For mean error use $L=1/2$, $\zeta_T=[L-m_T]_+$ and $c_0=1/24$. For recordwise error use $L=1$, $\zeta_T=1-m_T$ and $c_0=(1-\eta)/6$.

At each split use $\langle V_T+c_0[\zeta_T-\zeta_{T,\rm parent}]_+^2\rangle_T$ in the global test. For $i\in T$ the quadratic argument for the uniform triple with weights $1/3$ gives concavity and derivative at least $P(m_T)/3\ge B/3$. For $i\notin T$ the summand is constant. The averaged derivative is therefore at least $B/n$. This proves \eqref{eq:edge} with the average squared advance, keeping $B,Z,W,Q$ global. The terminal term bounds $c_0\langle(L-\zeta_T)^2\rangle_T$. On each path outside $A$ we have
\[
 \left\langle\sum_{\rm edges}[\Delta \zeta_T]_+^2+(L-\zeta_{T,\rm end})^2\right\rangle_T
 \ge L^2\left\langle\frac1{1+D_T}\right\rangle_T
 \ge\frac{L^2}{1+3D/n}.
\]
Indeed only steps in $T$ can contribute and $\langle D_T\rangle_T=3D/n$. The same telescoping and stochastic domination now give the stated expectation bound, with $c=L^2\lim_{\eta\to0}c_0$.

For achievability take the grid of \eqref{grid} with $\theta_j=v_j\theta_0$, $v_j=1-j/m$. For fixed $m$, $\theta_0=s+O(s^3)$. The first odd record has probability $s-s^2+O(s^3)$. At retry $1\le j<m$ the surviving scalar weight is $1/2+O(s)$, the flip weight is $(1-e^{-2\theta_0/m})/2$ and the interference factor is $1-e^{-2\theta_j}$. Hence that retry contributes $s^2v_j/m+O(s^3)$ at error $A_3 s^2 v_j^2+O(s^4)$. Tuning the initial setting as in \eqref{schedule} gives
\[
 \lim_{p_0\to0}\frac{p_0-p_{\rm sched}}{p_0^2}
 =1-\frac1m\sum_{j=1}^{m-1}H(v_j)
 =\Lambda+\frac1{2m}+\begin{cases}1/(8m^2)&\text{mean},\\0&\text{recordwise}.\end{cases}
\]
The grid takes at most $m$ parallel stages or $nm$ serial instruments. These constants hold after the accuracy limit for every $n\ge3$.

Jensen's inequality gives a lower bound of $c/(1+3h/n)$ on the limiting penalty for a mean or maximum budget $h$. For the $\gamma$-quantile multiply the bound by $\gamma$. Since a parallel stage serializes into at most $n$ instruments, the matching orders are $\Theta(n/\delta)$ in single-site steps and $\Theta(1/\delta)$ in parallel stages. The accuracy limit precedes the depth limit for each $n$.
\section{Successful records of optimal protocols}\label{app:rigidity}

We study families of feasible one-copy LOCC protocols, one for each tolerance. Let $r_\ell$ denote the unconditional probability of a refined success $\ell$, $y_\ell=\varepsilon_\ell/\varepsilon$, and $p_{\mathcal T}=\sum_\ell r_\ell$. Sums include integrals. Call a family optimal through second order if
$p_{\mathcal T}=p_0-\Lambda_H(a)p_0^2+o(p_0^2)$. All limits here hold at fixed populations.

\subsection{The distribution of rare successes for smooth penalties}
Take the hypotheses of Theorem~\ref{thm:penalty} and use $H=H_\phi$. Define continuous nondecreasing functions on $[0,1]$ by
\[
 c(t)=(H')^{-1}\left(\min\{H'(0),(a/b)H'(t)\}\right),
 \qquad d(t)=(H')^{-1}\left((b/a)H'(t)\right).
\]
The inverse here is the inverse of the strictly decreasing function $H'$. The function $c$ can be constant on an initial interval. The function $d$ is strictly increasing.

\begin{boxtheorem}[Distribution inside the tolerance interval]\label{thm:law}
For every family of feasible LOCC instruments optimal through second order and every $0<l<h<1$,
\begin{equation}\label{eq:measure}
 \lim_{\varepsilon\to0^+} p_0^{-2}\sum_{l<y_\ell<h} r_\ell
 =\int_{\sqrt l}^{\sqrt h} t\,d\mu(t),\qquad
 \mu(t)=a c(t)+b d(t),
\end{equation}
where the integral uses the Stieltjes measure of $\mu$. It is positive on every nonempty interior interval. For $p_{\max}\le1/2$ it equals $(h-l)/2$ for every penalty in Theorem~\ref{thm:penalty}.
\end{boxtheorem}
The normalization is per attempt. For repeated schemes apply the statement to the mixture weighted by the reach probabilities in Appendix~\ref{sec:Wmain}, before reducing the number of histories. The measure is specified on the open interval $(0,1)$. For the mean criterion,
$c(t)=\sqrt{[1-(a/b)(1-t^2)]_+}$ and $d(t)=\sqrt{1-(b/a)(1-t^2)}$, with $[v]_+=\max\{v,0\}$. The density in $y$ is $[a c'(\sqrt y)+b d'(\sqrt y)]/2$ almost everywhere. If $p_{\max}>1/2$ it has an integrable inverse square root singularity just above $y=1-b/a$.

\begin{proof}
For a smooth function $f$ supported on a compact subinterval of $(0,1)$ put
\[
 g_\xi(y)=g_\phi(y)+\xi f(y),\qquad
 H_\xi(t)=H(t)+\xi J(t),\qquad J(t)=t f(t^2).
\]
For either sign of sufficiently small $\xi$, the score remains decreasing. The profile remains increasing and strictly concave on $(0,1)$, with $H_\xi(t)<2t-t^2$ there. The relevant inequalities are strict on the support of the perturbation. Outside it all endpoint estimates and the cutoff $y\le3$ are unchanged. Thus the score argument in Appendix~\ref{app:penalty} gives
\begin{equation}\label{eq:tilted}
 \sum_\ell r_\ell g_\xi(y_\ell)
 \le p_0-\Lambda_{H_\xi}(a)p_0^2+o_\xi(p_0^2).
\end{equation}
Subtract the optimal probability $p_0-\Lambda_H(a)p_0^2+o(p_0^2)$, using $\sum r_\ell g_\phi(y_\ell)\ge\sum r_\ell$. Letting $p_0\to0$ before taking the two one-sided limits in $\xi$ fixes the limit of $p_0^{-2}\sum r_\ell f(y_\ell)$ as the derivative of $1-\Lambda_{H_\xi}(a)$ at zero.

This derivative is easiest to compute using the maximum in place of the minimum. The tie set has zero area because $H'$ is strictly decreasing. Up to ties, the term $aH'(v_L)$ is larger for $v_D\ge c(v_L)$ and the other term is larger for $v_L\ge d(v_D)$. Dominated differentiation and integration by parts yield
\[
 \int_0^1 J'(t)\{a[1-c(t)]+b[1-d(t)]\}\,dt
 =\int_0^1 t f(t^2)\,d\mu(t).
\]
The limiting measure has no interior atoms by continuity. Smooth upper and lower approximations to interval indicators give Eq.~\eqref{eq:measure}. Positivity follows from $b>0$ and strict increase of $d$. At $a=b$ both inverse maps reduce to the identity.
\end{proof}

\subsection{Combining a mean constraint with a cap on each record}
Let $p_{\max}\le1/2$. Keep mean infidelity at most $\varepsilon$ and require $\varepsilon_\omega\le\varepsilon(1+\kappa p_0)$ on every success for both classes, at fixed $\kappa\ge0$. Then
\begin{equation}\label{cap}
 \lim_{\varepsilon\to0}(\NL-\NS)
 =\max\{3/8,\,1/2-\kappa/2\}.
\end{equation}
SEP still achieves $p_0+O(p_0^3)$ because its parity construction meets even the original recordwise tolerance. LOCC must obey the mean bound and the recordwise bound at the enlarged tolerance. Substituting $p_0\sqrt{1+\kappa p_0}=p_0+\kappa p_0^2/2+O(p_0^3)$ into the latter gives the two lower bounds on cost.

For a fixed staircase let $R=\sum_\ell\Delta_\ell v_\ell$ and $B_*=\sum_\ell\Delta_\ell v_\ell(1-v_\ell^2)$. Choose the smaller of the initial settings that saturate the two constraints separately. The mean error increases locally with $s$, and the initial success has the largest error. Thus
\[
 s=p_0+\tfrac12 p_0^2\min\{\kappa,B_*\}+O(p_0^3).
\]
The success probability is $s-(1-R)s^2+O(s^3)$. After taking $p_0\to0$, refine the common staircase. Then $R\to1/2$ and $B_*\to1/4$, attaining Eq.~\eqref{cap} even at equality.

At $\kappa=1/4$ the normalized error $y=\varepsilon_\omega/\varepsilon$ of a successful record satisfies
\[
 (y-1)/p_0\ \longrightarrow\ 1/4
 \quad\text{in conditional probability}
\]
for every family attaining the mean optimum through second order under the cap. The deficit from the cap has mean $p_0/4+o(p_0)$ in units of $\varepsilon$. Records in the interior of $0<y<1$ exhaust this deficit even though their conditional probability on any compact subinterval vanishes \cite{sm}.

\paragraph{Typical records at the sharp cap.}
Assume $p_{\max}\le1/2$, $y\le1+p_0/4$ on every success, and second-order optimality under the mean constraint. Write $\mathbb E_s$ and $\Pr_s$ for conditioning on success. At $\xi=0$, \eqref{eq:tilted} and feasibility give
\[
 0\le \tfrac12 p_{\mathcal T}(1-\mathbb E_s y)
 =\sum r_\ell g_0(y_\ell)-p_{\mathcal T}=o(p_0^2).
\]
Hence $X=(1+p_0/4-y)/p_0\ge0$ has $\mathbb E_s X=1/4+o(1)$. For fixed $I=(l,h)$ strictly inside $(0,1)$, \eqref{eq:measure} and $p_{\mathcal T}\sim p_0$ give
\[
 \Pr_s(I)=O_I(p_0),\qquad
 \mathbb E_s[X\mathbf1_{\{y\in I\}}]\longrightarrow
 \tfrac12\int_l^h(1-y)\,dy ,
\]
where $\Pr_s(I)$ denotes $\Pr_s(y\in I)$ and the weighted limit follows by step approximation. For any $\rho>0$,
\[
 \Pr_s(X>\rho)\le \Pr_s(I)+
 \rho^{-1}\mathbb E_s[X\mathbf1_{\{y\notin I\}}].
\]
Take $p_0\to0$ first and then $l\downarrow0$, $h\uparrow1$. The integral with its prefactor tends to $1/4$, so $X\to0$ in probability. The nonzero limiting expectation comes from rare records. The cap makes $X$ nonnegative throughout this argument.

\subsection{A bound for finitely many interference scales}\label{app:levels}
For a nonzero refined success let $r_{\ell,-}$ be its probability if the relative GHZ phase is reversed, and call $r_\ell/r_{\ell,-}$ its interference scale (infinity if the denominator vanishes). This ratio is unchanged by subdividing a record into proportional Kraus operators. It describes a refined instrument, not just its delivered density operator. The reversed input is a mathematical test and need never be supplied.

\begin{boxtheorem}[Optimal cost with $K$ distinct ratios]\label{thm:levels}
Let $p_{\max}\le1/2$. Restrict one-copy LOCC to at most $K\ge1$ distinct interference scales on successful records, with $K$ fixed as $p_0\to0$. Under mean or recordwise error the supremal probability is $p_0-L_K p_0^2+o(p_0^2)$, where
\begin{equation}\label{eq:Kbound}
 L_K=1-\max_{0=u_0\le\cdots\le u_K=1}
 \sum_{j=1}^K\delta_j\left[p_{\max} H(u_j)+(1-p_{\max})H(u_{j-1})\right],\qquad
 \delta_j=u_j-u_{j-1}.
\end{equation}
In particular $L_1=1-p_{\max}$ for both criteria. For recordwise error $L_K=1/2+(1/2-p_{\max})/K$.
\end{boxtheorem}
The recordwise formula follows by subtracting the sum from the trapezoid rule for $H(t)=t$ and minimizing $\sum\delta_j^2$. Theorem~\ref{thm:depth} allows arbitrarily many distinct ratios. Under mean error, subtracting from the integral of the cubic gives the exact penalty
\begin{equation}\label{eq:Kmean}
 L_K-\frac38=\min_{\{u_j\}}\sum_j
 \left[(1/2-p_{\max})\delta_j\Delta H_j+
 \frac{u_j+u_{j-1}}8\,\delta_j^3\right],
 \qquad\Delta H_j=H(u_j)-H(u_{j-1}).
\end{equation}
For fixed $p_{\max}<1/2$ this is $\Theta(K^{-1})$, whereas at $p_{\max}=1/2$ it is $\Theta(K^{-2})$. Uniform grids give the upper bounds. For the first lower bound, Cauchy--Schwarz gives $\sum\delta_j\Delta H_j\ge(\int_0^1\sqrt{H'}\,dt)^2/K$. For the second, keep intervals with $u_j\ge1/2$. Their lengths sum to at least $1/2$, so the sum of their cubes is at least $1/(8K^2)$. These estimates concern $L_K$ after the small-error limit.

\begin{proof}[Proof of Theorem~\ref{thm:levels}]
Remove redundant grid points. On descent from $u_j$ to $u_{j-1}$, move a site of population $p_{\max}$ first, then each other site once, using Appendix~\ref{app:weightedw}. A flip at the first site gives an output at $u_j$. All other flips in this interval give outputs at $u_{j-1}$, with zero counted as failure. At each positive common setting the ratio is exactly the odd-to-even squared norm ratio, independent of the path. Thus at most $K$ ratios occur. Equation~\eqref{schedule} gives the claimed sum, including the initial output at $1$.

For the converse it suffices to treat sequences with $p_{\mathcal T}=p_0+O(p_0^2)$, taking a subsequence approaching the best second-order coefficient. Keep only positive-score successes in upper bounds, with score $g$ from Appendix~\ref{sec:maxoverlap}. The normalized ratios $\tau_\ell=r_\ell/(p_0 r_{\ell,-})$ of these records lie in a fixed compact interval by \eqref{eq:wchart}, and satisfy $\tau_\ell=t_\ell[1+O(p_0^2)]$ with $t_\ell=s_\ell/p_0$. Pass to a subsequence along which their at most $K$ values converge, padding by repetitions. At least one limit equals one. Otherwise $\tau_\ell g(\varepsilon_\ell)$ is uniformly below one, by $t_\ell^2\le y_\ell+O(p_0^2)$ and the unique maximum of $t(3-t^2)/2$ for the mean, or by $t_\ell\le1+O(p_0^2)$ for recordwise errors. Summing against $r_{\ell,-}$ would contradict $p_{\mathcal T}/p_0\to1$. Take the distinct limits in $(0,1]$ as the positive grid points. This gives at most $K$ intervals. We only need tight estimates at those points.

\paragraph{Interpolation on the cube.}
Write $y_{ij}=\min\{1,[(x_i-u_{j-1})/\delta_j]_+\}$, $Y_j=\prod_i y_{ij}$ and $Y_{j,-i}=\prod_{k\ne i}y_{kj}$. Use
\begin{align}
 B_0(x)&=\sum_j\Delta H_j Y_j,\nonumber\\
 V_0(x)&=\sum_j\Delta H_j\left[p_{\max}\delta_j Y_j+
 \sum_i p_i(x_i-u_j)_+Y_{j,-i}\right].\label{eq:gridpotential}
\end{align}
At a diagonal grid point $B_0(u_j\one)=H(u_j)$. Summation by parts gives
$V_0(\one)=\sum_j\Delta H_j(p_{\max}\delta_j+1-u_j)$, precisely the sum in \eqref{eq:Kbound}. On each cell these functions are affine in each variable separately. Both are nondecreasing, and $\partial_i V_0\ge p_i B_0$. Indeed for layer $j$ both sides vanish below $u_{j-1}$, agree above $u_j$, and inside the interval use $p_{\max}\ge p_i$.

Both functions are separately concave. For $B_0$ the successive slopes are $(\Delta H_j/\delta_j)Y_{j,-i}$, which decrease. For $V_0$ check the slope jump at $x_i=u_j$ with other coordinates at grid vertices, sufficient by multilinearity on each face. Only layers $j$ and $j+1$ change slope. The former loses a nonnegative amount. The latter gains nothing unless all other coordinates are at least $u_{j+1}$. In this last case, after dividing the loss and gain by their respective chord slopes $\Delta H_k/\delta_k$, they are
\[
 (p_{\max}-p_i)\delta_j+\sum_{k\ne i}p_k(x_k-u_j),
 \qquad
 p_{\max}\delta_{j+1}+\sum_{k\ne i}p_k(x_k-u_{j+1}).
\]
The difference is $(p_{\max}-p_i)\delta_j+(1-p_i-p_{\max})\delta_{j+1}\ge0$. The chord slopes are nonincreasing, proving the claim.

\paragraph{Extension to complex overlaps.}
We give the details since the interpolants have corners and $B_0$ can be below $H$ between knots. In the test of Appendix~\ref{sec:maxoverlap} take $\tau=1-\eta$ for both criteria. Put $h(v)=v+\eta v(1-v)$ componentwise and use
\[
 B=\eta+(1-\eta)B_0(h(x)),\qquad V=V_0(h(x))+\eta d,\qquad d=\sum_i p_i x_i .
\]
Thus $B(\one)=1$ and $V_i\ge p_i B$ because $h'\ge1-\eta$. Both functions have only downward slope jumps. So does $F/W$ at internal knots since $R>0$ and $Z$ is smooth there. At the cap use $D_i\ge\eta\lambda$ as before. In smooth cells $-B_{ii}\ge c_\eta B_i$ by the curvature of $h$. In \eqref{eq:maxmatrix} the radial entry for $B_i>0$ is consequently at least $c'_\eta B_i R$ at small $p_0$, since the possibly negative term is $B_i\,o(R)$. The squared off-diagonal divided by the diagonal product is now at most
\[
 C_\eta\frac{B_i T_0^3}{R(1+B_iR/\lambda)}
 \le C'_\eta\frac{\lambda T_0^3}{(\lambda+T_0^2)^2}=O_\eta(\sqrt\lambda).
\]
For $B_i=0$ the matrix is diagonal with nonnegative entries. Thus the integrated test bound still holds.

Since $B\ge\eta$, the lower estimate in \eqref{eq:intdisk} applies with $J=dB-V=O_\eta(B)$. If $t$ tends to zero then $B/t$ diverges. At an interior limiting knot $u_j$, the limiting $x_i$ are at least $u_j$, so $\liminf B\ge\eta+(1-\eta)H(u_j)>H(u_j)$. For limits above one use the strict slack of the cubic as in Appendix~\ref{app:disk}. At $t\to1$ the cap gives $x=\one$ eventually, so $B/t=1/t\ge g(\varepsilon_\omega)-O(p_0^2)$ and $J=1-V_0(\one)-\eta$. These alternatives are uniform by subsequences. Summing as in \eqref{eq:affinew} and then taking $\eta\to0$ gives the upper bound $p_0-[1-V_0(\one)]p_0^2+o(p_0^2)$ along the sequence. Maximizing over the grid proves \eqref{eq:Kbound}.
\end{proof}

\section{Exact cost of synchronized parity checks}\label{app:grid}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth]
\definecolor{sea}{HTML}{12677A}
\definecolor{rust}{HTML}{A14316}
\node at (2.2,3.65){\textbf{(a) Coherent retry}};
\node[draw=sea,fill=sea!6,align=center] (start) at (2.25,2.85){Measure local signs};
\node[draw=rust,align=center] (even) at (1.06,1.5){Even\\retain qubits};
\node[draw=sea,align=center] (odd) at (3.6,1.5){Odd\\deliver};
\node[draw=sea,align=center] (retry) at (1.82,.18){Reduce setting};
\draw[->](start.south)-|(even);
\draw[->](start.south)-|(odd);
\draw[->](even.south)--(retry.north -| even.south);
\draw[->,sea](retry.west)--(-.35,.18)|-(start.west);
\begin{scope}[xshift=5.55cm,x=4.1cm,y=2.95cm]
\node at (.5,1.237){\textbf{(b) Extra copies for $W_3$}};
\draw[->](0,0)--(1.07,0);
\draw[->](0,0)--(0,1.1);
\foreach \x/\lab in {0/-4,.3333/-3,.6667/-2,1/-1}
 \draw(\x,0)--++(0,-.03)node[below]{$10^{\lab}$};
\node at (.5,-.29){Infidelity $\varepsilon$};
\foreach \y in {0,0.5,1}\draw(0,\y)--++(-.02,0)node[left]{$\y$};
\draw[gray,dotted](0,.5)--(1,.5);
\draw[rust,thick,dashed](0,1)--(1,1)node[midway,below]{$m=1$};
\draw[rust,thick] plot coordinates {
(0.000000,0.6127962) (0.016667,0.6120716) (0.033333,0.6113039) (0.050000,0.6104904) (0.066667,0.6096286) (0.083333,0.6087154) (0.100000,0.6077479) (0.116667,0.6067227) (0.133333,0.6056365) (0.150000,0.6044855) (0.166667,0.6032659) (0.183333,0.6019737) (0.200000,0.6006043) (0.216667,0.5991533) (0.233333,0.5976157) (0.250000,0.5959864) (0.266667,0.5942597) (0.283333,0.5924300) (0.300000,0.5904910) (0.316667,0.5884362) (0.333333,0.5862586) (0.350000,0.5839508) (0.366667,0.5815051) (0.383333,0.5789132) (0.400000,0.5761663) (0.416667,0.5732552) (0.433333,0.5701700) (0.450000,0.5669004) (0.466667,0.5634353) (0.483333,0.5597630) (0.500000,0.5558713) (0.516667,0.5517472) (0.533333,0.5473768) (0.550000,0.5427458) (0.566667,0.5378386) (0.583333,0.5326393) (0.600000,0.5271308) (0.616667,0.5212953) (0.633333,0.5151139) (0.650000,0.5085669) (0.666667,0.5016338) (0.683333,0.4942931) (0.700000,0.4865223) (0.716667,0.4782981) (0.733333,0.4695965) (0.750000,0.4603925) (0.766667,0.4506608) (0.783333,0.4403753) (0.800000,0.4295097) (0.816667,0.4180377) (0.833333,0.4059332) (0.850000,0.3931708) (0.866667,0.3797260) (0.883333,0.3655762) (0.900000,0.3507012) (0.916667,0.3350843) (0.933333,0.3187131) (0.950000,0.3015812) (0.966667,0.2836896) (0.983333,0.2650484) (1.000000,0.2456796) };
\draw[sea,thick] plot coordinates {
(0.000000,0.4870106) (0.016667,0.4862410) (0.033333,0.4854259) (0.050000,0.4845625) (0.066667,0.4836480) (0.083333,0.4826794) (0.100000,0.4816533) (0.116667,0.4805666) (0.133333,0.4794155) (0.150000,0.4781963) (0.166667,0.4769050) (0.183333,0.4755372) (0.200000,0.4740885) (0.216667,0.4725542) (0.233333,0.4709291) (0.250000,0.4692079) (0.266667,0.4673851) (0.283333,0.4654545) (0.300000,0.4634100) (0.316667,0.4612447) (0.333333,0.4589516) (0.350000,0.4565234) (0.366667,0.4539519) (0.383333,0.4512290) (0.400000,0.4483459) (0.416667,0.4452931) (0.433333,0.4420610) (0.450000,0.4386392) (0.466667,0.4350167) (0.483333,0.4311821) (0.500000,0.4271232) (0.516667,0.4228275) (0.533333,0.4182815) (0.550000,0.4134711) (0.566667,0.4083817) (0.583333,0.4029979) (0.600000,0.3973036) (0.616667,0.3912820) (0.633333,0.3849156) (0.650000,0.3781863) (0.666667,0.3710754) (0.683333,0.3635634) (0.700000,0.3556305) (0.716667,0.3472564) (0.733333,0.3384205) (0.750000,0.3291019) (0.766667,0.3192800) (0.783333,0.3089344) (0.800000,0.2980454) (0.816667,0.2865942) (0.833333,0.2745639) (0.850000,0.2619395) (0.866667,0.2487094) (0.883333,0.2348659) (0.900000,0.2204067) (0.916667,0.2053368) (0.933333,0.1896700) (0.950000,0.1734322) (0.966667,0.1566642) (0.983333,0.1394268) (1.000000,0.1218061) };

\node[rust] at (.39,.695){$m=4$};
\node[sea] at (.34,.34){$m\to\infty$};
\end{scope}
\end{tikzpicture}
\caption{(a) An even outcome permits a retry if another check is available. (b) Copy counts $1/p_m$ minus $\coth\theta$, the cost of the separable parity construction, at equal recordwise tolerance for $W_3$. The curves compare specific protocols.}\label{fig:grid}
\end{figure}

Consider synchronized parity checks. For the initial setting $s$ write $\theta=\theta(s)$, where $\theta(s)=\sum_i\operatorname{arctanh}(p_i s)$. For $m$ checks including the first, the maximal success probability at fixed initial $s$ in this family is
\begin{equation}\label{grid}
 p_m=1-e^{-\theta}\cosh^m(\theta/m).
\end{equation}
Fix $0<s<1/p_{\max}$ and common settings $s=s_0>s_1>\cdots>s_{m-1}>s_m=0$. The zero endpoint is only bookkeeping. At the initial check use the two sign maps in Eq.~\eqref{eq:parityK}. After each even result apply the split in Eq.~\eqref{eq:recycle} at every site with $u'=v=s_j/s$, $u=s_{j-1}/s$. Stop on the first odd result, and declare failure if all $m$ checks are even. This family excludes conditional final filters. Since the odd norm squared divided by $s_j$ is a polynomial in $s_j^2$ with nonnegative coefficients, the initial check sets the worst infidelity.

Write $\theta_j=\theta(s_j)$ and $\delta_j=\theta_{j-1}-\theta_j$. The product of local overlaps at setting $s_j$ in modulus is $e^{-2\theta_j}$. In the scalar Gram weights the initial even sign has weight $1/2$. Subsequent even flips have combined weight $(1+e^{-2\delta_j})/2$ by multiplying the sign expectations. To obtain the physical failure probability one must also multiply by the final interference factor $1+e^{-2\theta_{m-1}}$. Thus
\begin{equation}
 1-p_{\rm grid}=\prod_{j=1}^m\frac{1+e^{-2\delta_j}}2
 =e^{-\theta_0}\prod_{j=1}^m\cosh\delta_j .
\end{equation}
Strict convexity of $\log\cosh$ forces equal spacings at the optimum. Since $\theta(s)$ increases strictly these settings exist uniquely. Equation~\eqref{grid} increases with $\theta$ at fixed $m$, so one uses the full recordwise tolerance whenever its root lies in this domain. The separable parity construction has probability $\tanh\theta$ by the odd-to-even norm ratio. For fixed $m$ the copy difference tends to $(1+1/m)/2$ as $\theta\downarrow0$. At fixed $\theta$ the limiting difference as $m\to\infty$ is $1/(1+e^\theta)$. For Fig.~\ref{fig:grid}(b) the three equal populations give $\theta=3\operatorname{arctanh}\sqrt{3\varepsilon/(1-\varepsilon)}$.

At fixed $\theta>0$ expanding $m\log\cosh(\theta/m)$ gives
\[
 1/p_m-1/(1-e^{-\theta})=\theta^2 e^{-\theta}/[2m(1-e^{-\theta})^2]+O_\theta(m^{-2}).
\]
Analyticity in $1/m$ at zero gives a marginal saving with the same coefficient times $m^{-2}$ and remainder $O_\theta(m^{-3})$.

\subsection{One check and a conditional filter}
For three sites the all-pass filter of Walther \emph{et al.} \cite{walther} has probability $(3t^2+t^6)/4$ and error $t^4/(3+t^4)$ in terms of its attenuation amplitude $t$. With $s=3t^2$ this is $p_0/4+O(p_0^3)$ at the error tolerance. Accepting all odd sign patterns recovers the full leading term $p_0$ but still costs one extra copy relative to SEP in the limit.

Waiting for the other signs lets a largest site filter for the missing sign. This reduces the excess to $1-p_{\max}$ even without retries. For $p_{\max}\le1/2$ this is optimal under either criterion among protocols with a single value of $r/r_-$ on refined successes \cite{sm}. Many different records can share this ratio. It measures the response to reversing the input phase.

\subsection{Costs at finite precision}
For $W_3$ at $99\%$ recordwise fidelity, four synchronized checks cost $2.570$ copies on average, versus $3.068$ for one check, $2.613$ for a conditional filter and $2.068$ for the SEP construction. Put $\theta=-\frac12\sum_i\log R_i(1)$ at the recordwise tolerance. For $m$ synchronized checks with no conditional filter, equal decrements of $\theta$ minimize the cost within this family \cite{sm},
\[
 N_m=[1-e^{-\theta}\cosh^m(\theta/m)]^{-1}.
\]
Compared with the separable parity construction of cost $\coth\theta$, this gives
\begin{align*}
 N_m-\coth\theta
 &=\frac{1}{1+e^\theta}+\frac{1}{2m}
 +O\!\left(\frac{\theta^2}{m}+\frac{\theta}{m^2}\right).
\end{align*}
Indeed $m\log\cosh(\theta/m)=\theta^2/(2m)+O(\theta^4/m^3)$ and $\theta^2 e^{-\theta}/(1-e^{-\theta})^2=1+O(\theta^2)$. The first term is $1/2-\theta/4+O(\theta^3)$. By monotonicity the first check count giving a difference below $1/2$ is asymptotic to $2/\theta$. This crossover compares two constructions. It explains why a fixed-error comparison cannot establish the limiting depth law.

\section{Recovery by groups of laboratories}\label{app:rescue}
Let $E,O$ denote the half-sum and half-difference of $B_\pm(s)$, with $E_B,O_B$ defined similarly on block $B$. Choose $s$ so that $O/\|O\|$ has infidelity $\varepsilon=A_3 s^2+O(s^4)$. Start from the even outcome $E/\|E\|$ with no new input.

\begin{boxtheorem}[Recovery probability and depth]\label{thm:block}
Fix a partition into $k\ge2$ blocks of populations $w_B=\sum_{i\in B}p_i$, with $M=\max_B w_B$. Allow joint operations inside each block and LOCC between blocks. Require infidelity at most $\varepsilon$ on each recovery success or on average conditional on recovery. Under either convention the supremal probability of recovery from $E/\|E\|$ is $\max\{1/2,M\}s^2+o(s^2)$ as $s\downarrow0$.

Let $h_\delta^{\rm rec}$ be the least positive budget on the maximum, mean or fixed quantile of the number of block instruments per recovery attempt allowing $\liminf_{s\to0}q_{\rm achieved}/s^2\ge\max\{1/2,M\}-\delta$. At fixed partition, as $\delta\downarrow0$,
\[
 h_\delta^{\rm rec}=\begin{cases}\Theta(\delta^{-1})&M<1/2,\\
 \Theta(1)&M\ge1/2.\end{cases}
\]
\end{boxtheorem}
Averaging here covers only recovered outputs. In the full task the first odd success also enters the average.

\begin{proof}
\emph{Two local directions per block.}
Parity makes $E_B$ and $O_B$ orthogonal. In the basis of their normalized versions, $E_B\pm O_B$ have coordinates $\|E_B\|$ times $\ket0\pm\sqrt{t_B}\ket1$, where
\[
 t_B=\frac{\|O_B\|^2}{\|E_B\|^2}
 =\tanh\!\left(\sum_{i\in B}\operatorname{arctanh}(p_i s)\right)
 =w_B s+O(s^3).
\]
Decode each logical zero as the block vacuum and each logical one as the single excitation with amplitudes $\sqrt{p_i/w_B}$. The target then has logical populations $w_B$.

\emph{Attainment.}
For $M\ge1/2$ use a largest block directly, before any decoding. The two contributions to $E$ are $E_B E_{\bar B}$ and $O_B O_{\bar B}$. On their normalized block directions the block analogue $L_B$ of Eq.~\eqref{flipfilter} sends $\ket{0_B}$ to $t_B\ket{1_B}$ and $\ket{1_B}$ to $\ket{0_B}$. Set it to zero on the orthogonal complement. Since $t_B<1$ for small $s$, this contraction implements $L_B E=\sqrt{t_B}\,O$ with conditional probability $t_B\|O\|^2/\|E\|^2=Ms^2+O(s^4)$. For a pair in uniform $W_4$, $t_B=(s/2)/(1+s^2/16)$.

For $M<1/2$ take $s'=\tanh s$. By concavity, $t_B\ge\tanh(w_B s)\ge w_B s'$. Hence filters $\operatorname{diag}(1,\sqrt{w_B s'/t_B})$ give the even state at setting $s'$ with probability $1-O(s^2)$. Its odd counterpart meets the original tolerance. The ratio of unwanted weight to target weight is $\sum_{j\ge1} A_{2j+1}(w)s'^{2j}$, where $A_d$ is the elementary symmetric polynomial. Each $A_d(w)\le A_d(p)$ since only distinct-block products survive, and $s'\le s$.

The common staircase with $m$ intervals gives coefficient $1/2-O(1/m)$ in $O_k(m)$ steps by the linear profile calculation above. Conditioning on even parity divides the retry mass by $1-O(s')$. These constructions meet the recordwise constraint.

\emph{Converse for a large block.}
Across a largest block and its complement, $E=E_B\otimes E_{\bar B}+O_B\otimes O_{\bar B}$. The smaller squared Schmidt coefficient is $M(1-M)s^2+O(s^4)$. The target requires $\min\{M,1-M\}$. The pure-state monotone $1-\lambda_{\max}$ of the reduced state \cite{vidal} differs from that target value by at most $\sqrt{\varepsilon_\omega}$ on a record of error $\varepsilon_\omega$, by trace distance contraction. Its conditional average thus differs by at most $\sqrt\varepsilon$. Monotonicity gives the matching upper bound for $M\ge1/2$.

\emph{Converse below half.}
Here $k\ge3$. Fix $C>2$ with $C^2 A_3(w)>A_3$. First allow recordwise error $A_3(w)T^2$, $T=Cs$. Project successful outputs locally onto the logical output spaces, rejecting if any projection fails. This costs at most $k$ extra steps, retains a fraction $1-O_C(s^2)$ of successes, and cannot increase their infidelity. Denote the projected success probability by $r$.

Use the recordwise test of Appendices~\ref{sec:maxoverlap}--\ref{app:disk} with populations $w$, scale $T$ in place of $p_0$, $\tau=1-\eta$ and the potential \eqref{eq:simpleV} of Appendix~\ref{app:path}. Its split and terminal inequalities are local and do not require an orthogonal input pair. Represent the normalized even state by two unit product vectors with common prefactor $1/\sqrt{2(1+Z)}$. Thus
\[
 z_B=\frac{1-t_B}{1+t_B},\quad Z=\prod_B z_B=1-2s+O(s^2),\quad
 W=\frac1{1+Z},\quad x_B=\rho+O_{C,\eta}(s),\quad \rho=\frac1{\tau C}<1.
\]
These columns represent the input, with equal branch norms and $W(1+\Re Z)=1$. Since $1-G(Z)-2\tau T\sum_B w_Bx_B=O_{C,\eta}(s^2)$, the root test and \eqref{eq:affinew} give
\[
 (1-o(1))r\le T\sum_{\rm success} F_\ell\le TF_{\rm root},\qquad
 \lim_{s\to0}\frac{TF_{\rm root}}{s^2}
 =\tau C^2\int_0^\rho P(t)\,dt+O_C(\eta)\ \longrightarrow\ \tfrac12
 \quad(\eta\downarrow0).
\]
Indeed $V(\rho\mathbf1)=\int_0^\rho P$ and $P(t)\to t$. The factor $C^2$ cancels against $\rho^2$, so the change in $A_3$ leaves the bound intact.

For the depth refinement use \eqref{eq:edge} with exponent two, progress $\zeta=1-\min_B x_B$ and $c_0=\tau(1/2-M)$ as in Appendix~\ref{app:path}. Now $Q_{\rm root}=1$ and the remaining distance is $1-\zeta_{\rm root}=\rho+O_{C,\eta}(s)$. On unsuccessful paths replace the unit distance in the telescoping proof by this distance. With $D'$ the physical number of steps including projections, the subtraction from $TF_{\rm root}$ is at least
\[
 \tau T^2 c_0(1-\zeta_{\rm root})^2\big(\mathbb E[(1+D')^{-1}]-r\big).
\]
Under budget $h$ the expectation is at least $\gamma/(1+h+k)$, taking $\gamma=1$ for maximum or mean and the specified quantile level otherwise. Since $\tau C^2c_0\rho^2=1/2-M$, sending $s\to0$ then $\eta\to0$ gives
\[
 \limsup_{s\to0}r/s^2\le\tfrac12-\frac{\gamma(1/2-M)}{1+h+k}.
\]
For conditional mean error, discard refined records above $A_3(w)C^2 s^2$ before projection. Markov's inequality loses at most a fraction $\varepsilon/[A_3(w)C^2 s^2]$ of successes without increasing depth. Projection retains a fraction $1-O_C(s^2)$ of the rest. The bound is independent of $C$ after the two limits, so sending $C\to\infty$ proves the same inequality for the original success probability. Omitting the subtraction gives the unrestricted bound.
\end{proof}

\paragraph{Minimum number of blocks needed for a sharp bound.}
A cut is sharp if its larger weight equals $\max\{1/2,p_{\max}\}$, and only then. Three blocks always suffice for probability. To preserve the divergent depth order when $p_{\max}<1/2$, all three weights must stay below half. For $n>3$, merge the two smallest of $j$ blocks while $j>4$. Their sum is at most $2/j<1/2$. Of four blocks the smallest two still sum to less than half unless all four are equal. In that case split any nonsingleton block in two and attach its parts to different remaining blocks. Only four equal singletons prevent this construction. For $p_{\max}\ge1/2$, isolating a largest site retains both the coefficient and bounded depth.

For example, a pair of sites in $W_4$ has exactly half the population. After the initial check, a joint filter on the pair attains the same leading recovery probability $s^2/2$ as four separate sites. The separate sites need order $1/\delta$ measurements to approach that coefficient within $\delta$, whereas the pair needs only one.
\section{Coherence during recovery}\label{app:noise}
\subsection{Local dephasing during a single wait}\label{app:wait}

Use separate sites and the even state of Theorem~\ref{thm:block}. Before any recovery operation, independently at each site $i$, completely dephase in the computational basis with probability $d_i=c_i\varepsilon$, with fixed $c_i\ge0$. Otherwise do nothing. The environment is inaccessible. There is no encoding before this wait and no further noise. Impose the original error bound on every refined success, using $1-\bra T\rho\ket T$ for its normalized mixed output.

\begin{boxtheorem}[One noisy wait]\label{thm:wait}
For the single wait above, fix $n\ge3$ and positive populations. Set $a=\max\{1/2,p_{\max}\}$ and
\[
 C=2\sum_i c_i p_i(1-p_i),\qquad t=\sqrt{\max\{0,1-C\}} .
\]
As $s\downarrow0$, the supremal LOCC recovery probability conditional on even parity under recordwise error is
\[
 q_{\rm wait}=[t-(1-a)t^2]s^2+o(s^2).
\]
If $C>1$, no successful record is possible for sufficiently small $s$.
\end{boxtheorem}

\begin{proof}
\emph{An error that postselection cannot remove.}
On a fixed successful product Kraus record every component with at least one dephased site is separable across such a site's cut. Its infidelity is at least $\min_i\min\{p_i,1-p_i\}>0$. Thus these components together have conditional weight $O(\varepsilon)$, uniformly even on rare records. The probability of this record on the clean input is therefore $1+O(\varepsilon)$ times its noisy probability. Write $Y$ for the normalized clean output and $\varepsilon_0$ for its infidelity, so $\varepsilon_0=O(\varepsilon)$.

Split $Y=X_0+X_1$ by inserting the two computational basis projectors at site $i$ before the Kraus map, with the same normalization for both terms. Each $X_j$ is product across this cut. With $\Pi=I-\ket T\bra T$ and $p=p_i$, $b=1-p$, we claim
\[
 \|\Pi X_0\|^2+\|\Pi X_1\|^2\ge 2pb-o(1).
\]
To see uniformity, take any sequence violating the bound by a fixed amount. Both vectors are bounded since $\|\Pi X_j\|^2\ge\min(p,b)\|X_j\|^2$. Pass to a limit with $Y=T$ up to phase. The two local factors on each side span its Schmidt support because the sum has rank two. In Schmidt bases their matrices sum to $\operatorname{diag}(\sqrt p,\sqrt b)$. Vanishing of both determinants gives
\[
 X_0=\begin{pmatrix}\sqrt p\,z&u\\v&\sqrt b(1-z)\end{pmatrix},
 \qquad uv=\sqrt{pb}\,z(1-z).
\]
Consequently
\[
 \|\Pi X_0\|^2=pb|2z-1|^2+|u|^2+|v|^2\ge pb,
\]
using $2\sqrt{pb}\ge4pb$ and $(2z-1)^2+4z(1-z)=1$. The two projected norms agree, a contradiction.

Dephasing only site $i$ replaces the clean projector by $\sum_j\ket{X_j}\bra{X_j}$ in clean probability units. This event has prior probability $c_i\varepsilon+O(\varepsilon^2)$. Keeping the clean and single-site terms in the error numerator and using the probability ratio gives
\[
 \varepsilon\ge \varepsilon_0+C\varepsilon-o(\varepsilon).
\]
This excludes $C>1$. Otherwise every accepted record of the same instrument on the clean input meets any fixed relaxed cap $r^2\varepsilon$ with $r>t$, eventually.

\emph{Clean recovery at a reduced tolerance.}
For $0<r<1$ apply the recordwise test of Appendix~\ref{sec:maxoverlap} at scale $T_0=r\sqrt{\varepsilon/A_3}=rs+O(s^3)$ with $\tau=1-\eta$ and the pair potential \eqref{eq:wpair}. At the even root $x_i=1$ for all $i$, $B=1$, $Z=1-2s+O(s^2)$ and $W=1/(1+Z)$. Thus
\[
 T_0F_{\rm root}/s^2=r-\tau r^2[1-V(\one)]+O_r(\eta)+o_\eta(1).
\]
The terminal inequality \eqref{eq:affinew} bounds the clean probability by $(1+o(1))T_0 F_{\rm root}$. Send $s$ then $\eta$ to zero, using $V(\one)\to a$. Let $r\downarrow t$ for $t<1$, including zero. For $t=1$ use Theorem~\ref{thm:block} directly.

\emph{Attainment.}
For $0<r<t$ lower all settings from $1$ to $r$ one site at a time, offering a flip at $r$ in \eqref{eq:recycle}. On a flip filter the others to $r$ and stop. Each site offers weight $p_i s(1-r)+O(s^2)$. The even normalization tends to $1/2$ and the odd interference factor is $2rs+O(s^2)$, giving $r(1-r)s^2+O(s^3)$ in total. With probability tending to one no flip occurs, leaving the even state at $rs$. The clean schedules of Theorem~\ref{thm:block} there recover another $ar^2s^2+o(s^2)$.

Every successful local update after the wait is diagonal for unchanged sign or antidiagonal for a flip, by \eqref{eq:recycle} and its column construction. Thus it commutes as a map with dephasing. Success probabilities are unchanged, and the output is the dephased clean odd state at setting at most $rs$. Its infidelity is at most $(r^2+C)\varepsilon+o(\varepsilon)$ since completely dephasing $T$ at site $i$ costs $2p_i(1-p_i)$. This is admissible. Refine the schedules and send $r\uparrow t$ after the accuracy limit. For $t=0$ the zero lower bound suffices.
\end{proof}

For example, take $d_i=4\varepsilon/5$ for all sites. Both $(1/2,1/4,1/4)$ and $(1/2,3/8,1/8)$ have the same geometric entanglement and ideal recovery coefficient $1/2$. Yet $C=1$ for the first and $19/20$ for the second. Only the latter retains a positive coefficient of $s^2$. The difference comes from the local linear entropies $1-\trc(\rho_i^2)=2p_i(1-p_i)$. This test concerns a single wait before recovery. It does not model repeated dephasing during the protocol.

\Needspace{10\baselineskip}\subsection{Losing the phase between excitation sectors}\label{app:sector}

For three sites the even vector is exactly $\ket E=\ket{000}+s\ket P$, where
\[
 \ket P=\sum_{i<j}\sqrt{p_i p_j}\ket{1_i1_j},\qquad
 A_2=\|P\|^2,\qquad Z_E=1+A_2 s^2 .
\]
The following channel leaves all coherence \emph{within} the pair sector intact. Before the parties act, couple the two sectors to unit environment vectors $\alpha,\beta$ and trace out the environment. Thus a purification is
\[
 (\ket{000}\ket\alpha+s\ket P\ket\beta)/\sqrt{Z_E},
 \qquad d=1-|\langle\alpha|\beta\rangle|.
\]
For $d=1$ one can equivalently apply either identity or $\operatorname{diag}(1,i)^{\otimes3}$ with equal probability and erase the choice. Retaining that bit would allow reversal.

\begin{boxtheorem}[Loss of sector coherence]\label{thm:sector}
Fix three positive populations and the original tolerance $\varepsilon=A_3s^2/(1+A_3s^2)$. If $\varepsilon/d\to0$ as $s\downarrow0$, the optimal recovery probabilities satisfy
\[
 q_X=A_3 s^4+o(s^4),\qquad X\in\{\mathrm{LOCC},\mathrm{SEP}\}.
\]
This holds for recordwise error and for mean error conditional on recovery. Neither an environment record nor a new input is available.

For $d=c\varepsilon$ at fixed $c\ge0$, the order changes at a target-dependent threshold,
\[
 c_*=\frac{1}{2\min_i p_i(1-p_i)},\qquad
 q_X=\begin{cases}\Theta(s^2)& c<c_*,\\
                   \Theta(s^{5/2})& c=c_*,\\
                   \Theta(s^4)& c>c_* .
      \end{cases}
\]
Equation~\eqref{eq:window} below also gives uniform orders in a shrinking neighborhood of the threshold.
\end{boxtheorem}

\begin{proof}
Apply $L_i$ from \eqref{flipfilter} at all three sites and require all to pass. Their product sends the vacuum to $A_3s^3\ket{111}$ and $s\ket P$ to $\sqrt{A_3}s^2\ket T$, where $T=W(\mathbf p)$. Orthogonality gives infidelity exactly $\varepsilon$ and probability $A_3 s^4(1+A_3s^2)/Z_E$ at every visibility. Related local filtering for W distillation was studied in Ref.~\cite{quasi}.

For the converse consider a product Kraus record $K$ of probability $r/Z_E>0$. Write
\[
 v=K\ket{000}/\sqrt r,\quad w=sK\ket P/\sqrt r,\quad
 Y=v\otimes\alpha+w\otimes\beta,\quad
 \Pi=I-\ket T\bra T .
\]
Thus $\|Y\|=1$ and $\|(\Pi\otimes I)Y\|^2=\varepsilon_\omega$. We may take $\langle\alpha|\beta\rangle=1-d$ real by a known common phase rotation. The environment Gram matrix has least eigenvalue $d$, hence
\[
 \varepsilon_\omega\ge d(\|\Pi v\|^2+\|\Pi w\|^2),\qquad \|\Pi v\|^2\ge E_G(T)\|v\|^2 .
\]

\emph{A probability bound from a quartic.}
Let $\Delta(X)$ be Cayley's hyperdeterminant, the discriminant of the binary quadratic $\det(x X_0+y X_1)$ for the two matrix slices of $X$. Write $D\Delta_X$ for its differential with Euclidean dual norm. The first local map changes variables in the quadratic. The other maps multiply the quadratic by $\det K_2\det K_3$. Thus $\Delta(KX)=J^2\Delta(X)$ with $J=\prod_i\det K_i$. Direct expansion gives
\[
 \Delta(\ket{000}+sP)=4s^3A_3,\qquad
 D\Delta_P=4A_3\bra{000},\qquad D\Delta_T=4\sqrt{A_3}\bra{111}.
\]
Put $m=\|K\ket{111}\|^2$. The chain rule gives $D\Delta_w=4A_3(s/\sqrt r)^3 J^2\bra{000}K^{-1}$. Since $\|\bra0 K_i^{-1}\|=\|K_i\ket1\|/|\det K_i|$, we obtain the exact identity
\begin{equation}\label{eq:sectoridentity}
 r\|D\Delta_w\|^2=4 A_3 s^3 m\,|\Delta(v\pm w)|.
\end{equation}
It extends to singular maps by continuity. The magnitude on the right is the same for both signs.

After tracing out the environment, $\varepsilon_\omega=(1-d/2)\|\Pi(v+w)\|^2+(d/2)\|\Pi(v-w)\|^2$. If $v,w$ are bounded, one of $v\pm w$ has projection onto $T^\perp$ of norm at most $\sqrt{\varepsilon_\omega}$. Since $\Delta(T)=0$, Taylor expansion gives $|\Delta(v\pm w)|=O(\sqrt{\varepsilon_\omega})$ for that sign.

\emph{Sharp coefficient for $\varepsilon/d\to0$.}
Restrict to $\varepsilon_\omega\le\sqrt{\varepsilon d}$. Then $v=o(1)$ and $w$ approaches $T$ up to phase, uniformly on these records. Hence $\|D\Delta_w\|^2=16A_3+o(1)$. The chosen vector has norm $1+o(1)$, so expansion around its projection onto $T$ gives $|\Delta(v\pm w)|\le(4\sqrt{A_3}+o(1))\sqrt{\varepsilon_\omega}$. By \eqref{eq:sectoridentity},
\[
 r\le(1+o(1))s^3\sqrt{A_3 \varepsilon_\omega}\,m .
\]
Completeness on $\ket{111}$ gives $\sum m\le1$. If $R$ sums $r$ over all successes, $\sum er\le\varepsilon R$ under either criterion. The discarded high-error records contribute at most $\sqrt{\varepsilon/d}\,R$. On the remaining records use $r\le(1+o(1))s^2 A_3^{1/3}m^{2/3}(er)^{1/3}$. H\"older's inequality gives
\[
 (1-\sqrt{\varepsilon/d})R
 \le (1+o(1)) s^2 A_3^{1/3}(\varepsilon R)^{1/3}.
\]
Solving for $R/Z_E$ gives the claimed coefficient.

\emph{Below the threshold.}
For either class $q_X=O(s^2)$ for every $d$. Generate the phase noise by shared randomness and refine the output to include that choice for the bound. This preserves mean infidelity, which suffices also for recordwise error. The composite instrument on the pure even input is separable across any one-site cut. Use the pure-input ensemble equivalence \cite{gg} on this cut. The same smaller-Schmidt-coefficient argument as in Theorem~\ref{thm:block} gives the upper order.

For $c<c_*$ choose a minimizing site $i$. Apply $L_i$ at that site alone, followed by $\operatorname{diag}(1,\sqrt{u})$ at every site, with fixed $0<u<1$. This attenuates each excitation equally. In the single-excitation sector, only the term at site $i$ carries $\alpha$, so its normalized fidelity is $1-2p_i(1-p_i)d$. The triple component has weight relative to that sector $A_3u^2 s^2$. The resulting error is
\[
 \frac{A_3u^2s^2+2p_i(1-p_i)d}{1+A_3u^2s^2},
 \qquad q=p_i u s^2+O(s^4).
\]
Thus for $2p_i(1-p_i)c<1$ one can choose $u$ small enough to retain order $s^2$.

\emph{The transition region.}
Put $g=d/(c_*\varepsilon)-1$ and $\lambda=s+|g|$. Uniformly as $(s,g)\to(0,0)$ we will prove the stronger bounds
\begin{equation}\label{eq:window}
 q_X=\begin{cases}
 \Theta(s^2\sqrt{\lambda})&g\le0,\\
 \Theta(s^4/\lambda^{3/2})&g\ge0 .
 \end{cases}
\end{equation}
The constants may depend on the fixed target. The two expressions have the same order throughout $|g|=O(s)$. In terms of the lost coherence $d$, the width of this region is of order $s^3$.

\emph{Two constraints on a record.}
Retain $\varepsilon_\omega\le2\varepsilon$. These records carry at least half the success probability and still have mean error at most $\varepsilon$. Write
\[
 t=\|\Pi(v+w)\|,\quad h=\|D\Delta_w\|,\quad b=\|K\ket O\|^2 .
\]
Here $v,w$ are bounded, $t=O(s)$ and $\|v+w\|^2=1+O(s^2)$. Applied to the two product terms of $K E$, phase reversal \eqref{eq:ratio} gives the first bound below, since reversing one term gives $K O$. The second follows from \eqref{eq:sectoridentity} and $|\Delta(v+w)|=O(t)$,
\begin{equation}\label{eq:twobudgets}
 r\le C b t,\qquad rh^2\le C s^3 m t .
\end{equation}
Throughout this argument $C$ denotes a target-dependent constant that may increase from line to line. Completeness gives $\sum b\le\|O\|^2=O(s)$ and $\sum m\le1$.

We next quantify the cost of small $h$. In local bases starting with $K_i\ket1/\|K_i\ket1\|$, $w$ has only vacuum and three single-excitation amplitudes $b_i'$. No column can vanish at small error. The two largest $|b_i'|$ are bounded away from zero. Otherwise, by compactness, $w$ tends along a subsequence to a product vector or zero and $v+w$ to $T$ up to phase. This contradicts the product rank of $T$. The triple derivative in these bases has modulus $4|\prod_i b_i'|$ by local unitary covariance. Hence removing the smallest single-excitation term changes $w$ by at most $Ch$ and makes it product across the corresponding cut $i$.

For clarity, the two-product estimate of Theorem~\ref{thm:wait} is stable under this perturbation. After a phase choice the modified sum differs from $T$ by $O(h+t+s^2)$. Project both summands onto the Schmidt supports of $T$ across cut $i$. This preserves their product form and can only reduce their projected errors $\|\Pi\,\cdot\,\|$. If the perturbation is small, the resulting sum $M$ is invertible as a two-by-two matrix. Left multiplication by $\operatorname{diag}(\sqrt{p_i},\sqrt{1-p_i})M^{-1}$ restores the exact sum and changes each bounded summand by $O(h+t+s^2)$. The exact estimate therefore gives
\[
 \|\Pi v\|^2+\|\Pi w\|^2\ge 1/c_*-C(h+t+s^2).
\]
For larger perturbations this holds by increasing $C$. Using $\varepsilon_\omega=(1-d)t^2+d(\|\Pi v\|^2+\|\Pi w\|^2)$ and absorbing $O(s^2t)$ into $t^2/4+O(s^4)$ yields
\[
 t^2/2+g\varepsilon\le \varepsilon_\omega-\varepsilon+C(s^2h+s^4).
\]

Let $R=\sum r$ on the retained set and $y^2=\sum rt^2/R$, assuming $R>0$. By \eqref{eq:twobudgets}, H\"older gives $R\le C(\sum b)^{2/3}(Ry^2)^{1/3}$, and Cauchy--Schwarz gives $\sum rh\le Cs^{3/2}\sum\sqrt{mrt}\le Cs^{3/2}\sqrt{Ry}$. Averaging now yields
\[
 R\le Csy,\qquad y^2/2+g\varepsilon\le C(s^{7/2}\sqrt{y/R}+s^4).
\]
The first inequality quantifies the need for a nonzero clean error to recover at all. The second limits how much of this error the noise budget permits. For $y$ above a sufficiently large multiple of $s\sqrt\lambda$, the second bound implies $R\le Cs^7/y^3$. Otherwise the first gives $R\le Cs^2\sqrt\lambda$. These suffice for $g\le s$. For $g>s$, absorb $Cs^4$ into $g\varepsilon/2$ to obtain
\[
 R\le Cs^7\,y/(y^2+gs^2)^2\le Cs^4/g^{3/2}.
\]
Since $q\le2R/Z_E$, this proves the upper bounds for SEP with mean error. For fixed $g>0$ the same estimates hold with constants depending on $g$, giving $O(s^4)$. The three filters at the start of the proof attain this order.

\emph{Opposite phases attain the bounds.}
Relabel a minimizing site as site 1. Set $x=s\sqrt\lambda/2$, $u=\sqrt{x/s}$, and choose $a=0$ for $g<-s$ and $a=\lambda$ otherwise. Use one product filter with local matrices
\[
 F_1=\begin{pmatrix}0&1\\p_1 s u&0\end{pmatrix},\qquad
 F_j=\begin{pmatrix}1&\eta_j/\sqrt{p_j s}\\
 \eta_j\sqrt{p_j x}&u\end{pmatrix},
 \quad \eta_2=-\eta_3=i\sqrt a .
\]
Divide $F_2,F_3$ by their respective Frobenius norms to make them contractions. Before this rescaling, each $F_j$ for $j=2,3$ sends a local direction in $B_\pm(s)$ to $(1\pm\eta_j)$ times its counterpart in $B_\pm(x)$. The phases cancel in the product, while $F_1$ contributes $\pm\sqrt{p_1 s}$. In units of $(1+a)\sqrt{p_1 s x}$ the clean output and its vacuum contribution are therefore
\[
 Y_0=\ket{O(x)}/\sqrt{x},\quad
 v_0=\frac{\sqrt{p_1}}{1+a}\ket1
 \bigotimes_{j=2,3}(\ket0+\eta_j\sqrt{p_j x}\ket1).
\]
The opposite phases reduce the contribution exposed to dephasing without changing the desired single-excitation amplitudes. In fact $\Pi Y_0=\sqrt{A_3}x\ket{111}$ and
\[
 \|\Pi v_0\|^2+\|\Pi(Y_0-v_0)\|^2
 =2p_1(1-p_1)(1-2a)+O(\lambda^2).
\]
Here the pair amplitudes of $v_0$ contribute $O(ax)$ and its triple amplitude is $O(ax)$. The noisy squared norm in these units is $1+O(s^2)$. Thus
\[
 \varepsilon_\omega/\varepsilon=1+g-2a+\lambda/4+O(\lambda^2)<1 .
\]
Indeed $g< -s$ gives $g<-\lambda/2$, and otherwise $a=\lambda$. Each squared Frobenius norm is of order $1+a/s$, so the product filter succeeds with probability $\Theta(sx/(1+a/s)^2)$. This gives \eqref{eq:window} by LOCC even under recordwise error.
\end{proof}

\paragraph{Example for the symmetric three-site state.}
For $W_3$, $p_i=1/3$ gives $A_3=1/27$ and $c_*=9/4$. Complete dephasing between the two sectors reduces the optimal LOCC recovery probability from $s^2/2+o(s^2)$ to $s^4/27+o(s^4)$. Each sector retains its internal coherence.

A nondestructive sector label would allow recovery with leading probability $s^2/3$. The pair sector has probability $s^2/(3Z_E)=s^2/(3+s^2)$, and flipping all three qubits converts it exactly. Successes from the vacuum have infidelity bounded away from zero and can contribute only a vanishing fraction. Measuring each site to infer the label would also reveal the positions of the excitations.

\end{document}